\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.3in,textheight=8.9in,
  hcentering,top=1.0in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={Optimal-Window Diffusive Cutoff and Critical Non-Cutoff for the Open Weakly Asymmetric Simple Exclusion Process},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Interacting particle systems, open-boundary weakly asymmetric simple exclusion process, mixing times, total-variation cutoff, Liggett reservoirs},
  pdfkeywords={open WASEP, mixing time, total-variation cutoff, optimal cutoff window, critical weak asymmetry, Liggett reservoirs, height coupling, discrepancy obstructions}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Qprob}{\mathbb{Q}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{-1.8em}
    \parbox{0.94\linewidth}{\centering\Large\bfseries\@title\par}\par
    \vspace{0.7em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{0.35em}
    \@date
  \end{center}}
\makeatother

\title{Optimal-Window Diffusive Cutoff and Critical Non-Cutoff for the Open Weakly Asymmetric Simple Exclusion Process}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-03}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We prove that the open weakly asymmetric simple exclusion process with Liggett reservoirs has total-variation mixing time $\Theta_\varepsilon(N^2)$ and no cutoff along any subsequence when the bias is $b_N=\gamma N^{-1/2}(1+O(N^{-\eta}))$ and the reservoir densities are fixed interior values $L\ge1/2\ge R$ or $O(N^{-1/2})$ perturbations of one half. Here $\gamma,\eta>0$. This resolves the critical mixing conjecture of Ferrari and Schmid. For bias $b_N=\gamma N^{-\alpha}(1+O(N^{-\eta}))$ with $1/2<\alpha\le1$, we prove cutoff with optimal window of order $N^2$ in the same closed maximal-current sector and for arbitrary fixed interior reservoirs when $\alpha=1$. The center is $N^2 g_*^{-1}\log(1/a_N)$, where $g_*$ is the discrete height gap and $a_N=\sqrt N\log(p_N/q_N)$. The proof uses a height coupling and an endpoint determinant.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

When both reservoirs have density one half, $L=R=1/2$, the stationary occupations are independent fair coin tosses, whatever the bias. Consider the two laws obtained from a full and an empty segment. Under the usual coupling the excess particles can disappear only at the ends. At the critical bias $b_N=\gamma N^{-1/2}$, even the best coupling of the two laws leaves an expected Hamming distance of at least a constant times $\sqrt N$ at any fixed positive multiple of $N^2$. This expectation takes time of order $N^2\log N$ to fall below one. We show that the chain mixes in total variation in time of order $N^2$, as conjectured by Ferrari and Schmid~\cite{FS26}.

The logarithm enters when we bound the probability of a discrepancy by the expected number of discrepancies. To avoid this loss we pass to heights. With the convention $h_i-h_{i-1}=\eta_i-1/2$, one jump changes just one height, even at a reservoir. Translating an entire height path leaves the configuration unchanged. We can therefore place one path just above another even if the occupations are unordered.

The height exponential $Z_i=\exp(\lambda h_i)$, with $\lambda=\log(p/q)$ the log ratio of the jump rates, has linear drift. Dividing by the positive ground state $\phi_i$ of the drift matrix puts profiles on a common scale after a period of smoothing. Where the paths are apart, we increase the rates of moves towards each other by $U N^{-3/2}$. Over one diffusive time interval the likelihood ratio has second moment at most $\exp(CU^2)$. On long intervals of separation the stationary path supplies many such moves. On short intervals even one available move per component gives enough quadratic variation to control the time to contact.

The lower bound uses the basic occupation coupling. The determinant $z_i^+z_j^--z_i^-z_j^+$ of two normalized height exponentials evolves in expectation according to two deterministic heat flows. At the endpoints it detects the first nonconstant mode. This gives a lower bound without any estimate on the inverse moments of the random masses.

\subsection{Reservoirs and mixing times}\label{subsec:model}

For $N \ge 1$ a configuration is a vector $\eta \in \{0,1\}^N$. In continuous time a particle jumps across an interior bond $\{i,i+1\}$ to the right at rate $p = (1+b)/2$ and to the left at rate $q = (1-b)/2$, provided the destination is vacant. We take the bias $b = b_N \in (0,1)$ to satisfy
\begin{equation}\label{eq:bias-scaling}
  b_N = \gamma N^{-\alpha}\bigl(1 + O(N^{-\eta})\bigr)
\end{equation}
for fixed $\gamma > 0$, $\eta > 0$, and $0 < \alpha \le 1$, taking $N$ sufficiently large that $0 < b_N < 1$. The Liggett rates at the two endpoints are given below.
\begin{center}
\begin{tabular}{lcc}
\toprule
Endpoint & Injection into a hole & Removal of a particle \\
\midrule
Left (site $1$) & $p L$ & $q(1-L)$ \\
Right (site $N$) & $q R$ & $p(1-R)$ \\
\bottomrule
\end{tabular}
\end{center}
The effective densities $L = \rho_L$ and $R = \rho_R$ may depend on $N$ within $[\ell, 1-\ell]$ for a fixed $0 < \ell < 1/2$. In particular, the left injection rate divided by $p$ plus the left removal rate divided by $q$ equals $1$, with $p$ and $q$ interchanged on the right.

At bulk density $r$, the differences between the left and right boundary currents and the bulk current $br(1-r)$ (with right current counted as output) satisfy the exact identities
\begin{equation}\label{eq:eff-currents}
\begin{aligned}
  pL(1-r) - q(1-L)r - br(1-r) &= (L-r)(p - br), \\
  p(1-R)r - qR(1-r) - br(1-r) &= (r-R)(q + br).
\end{aligned}
\end{equation}
The currents therefore balance at the respective densities $L$ and $R$, distinct from the isolated boundary-clock injection fractions $pL/(q+bL)$ and $qR/(p-bR)$.

Write $\pi_N$ for the unique invariant law, $\cP_u$ for the transition kernel at physical time $u \ge 0$, and
\[
  d_N(u) = \max_{\eta \in \{0,1\}^N} \|\cP_u(\eta,\cdot) - \pi_N\|_{\TV},
  \qquad
  t_N(\varepsilon) = \inf\{u \ge 0 : d_N(u) \le \varepsilon\},
\]
where $\|\mu - \nu\|_{\TV} = \frac{1}{2}\sum_\eta |\mu(\eta) - \nu(\eta)|$. The sequence exhibits \emph{cutoff} if $t_N(\varepsilon)/t_N(\varepsilon') \to 1$ as $N \to \infty$ for every $0 < \varepsilon, \varepsilon' < 1$. A \emph{window} $w_N$ bounds every fixed-level displacement $|t_N(\varepsilon) - t_N^0| = O_\varepsilon(w_N)$ from a common center $t_N^0$, and has \emph{optimal order} if there exist two fixed levels $0 < \varepsilon < \varepsilon' < 1$ with $\liminf_N (t_N(\varepsilon) - t_N(\varepsilon'))/w_N > 0$, ruling out any window $o(w_N)$ even after re-centering.

\subsection{The cutoff window and the critical conjecture}\label{subsec:main-thm}

Two quantities determine the location of the window. One is the size of the fluctuations in the height exponential. The other is the rate at which its deterministic evolution approaches the ground state. In diffusive units the latter rate depends on both boundary conditions. We write
\begin{equation}\label{eq:spec-params}
\begin{aligned}
  \lambda &= \log(p/q), \qquad a = \sqrt{N}\,\lambda, \qquad s = \sqrt{pq}, \\
  D_0 &= N\bigl(\tfrac{1}{2} - s + b(\tfrac{1}{2} - L)\bigr), \qquad
  D_1 = N\bigl(\tfrac{1}{2} - s + b(R - \tfrac{1}{2})\bigr).
\end{aligned}
\end{equation}
The $(N+1)\times(N+1)$ symmetric matrix on $\{0,\ldots,N\}$ governing the height drift, up to a scalar shift, is
\begin{equation}\label{eq:H-def}
  H = N^2 s\,\Delta + N\diag(D_0, 0, \ldots, 0, D_1),
\end{equation}
where $(\Delta f)(i) = \sum_{|j-i|=1}(f(j) - f(i))$ is the discrete Neumann Laplacian on the path $\{0,\ldots,N\}$. Let $g_* = E_0 - E_1$ denote the difference between the two largest eigenvalues of $H$.

\begin{theorem}[Diffusive cutoff and critical non-cutoff]\label{thm:main}
Assume~\eqref{eq:bias-scaling} with $1/2 \le \alpha \le 1$, that $L, R \in [\ell, 1-\ell]$ for fixed $0 < \ell < 1/2$ (allowing dependence on $N$), and that $D_j \to d_j \in [-\infty, \infty)$ as $N \to \infty$ for $j = 0, 1$. Then $g_* \to g > 0$, where $g$ is the difference between the two largest real eigenvalues of the continuum Sturm--Liouville problem
\begin{equation}\label{eq:continuum-robin}
  \tfrac{1}{2} f'' = E f \quad \text{on } (0,1), \qquad
  \tfrac{1}{2} f'(0) = -d_0 f(0), \qquad
  \tfrac{1}{2} f'(1) = d_1 f(1),
\end{equation}
with the Robin condition at an endpoint $j \in \{0,1\}$ replaced by the Dirichlet condition $f(j) = 0$ whenever $d_j = -\infty$.
\begin{enumerate}
\item \emph{(Supercritical diffusive regime, $1/2 < \alpha \le 1$.)} Put $u_N = g_*^{-1}\log(1/a)$. For every fixed $0 < \varepsilon < 1$,
\[
  t_N(\varepsilon) = N^2 u_N + O_\varepsilon(N^2).
\]
Consequently, the chain exhibits total-variation cutoff at $N^2 u_N$ with window of optimal order $N^2$, and $\liminf_{N\to\infty} d_N(N^2(u_N + v)) > 0$ for every fixed $v \in \R$.
\item \emph{(Critical noise regime, $\alpha = 1/2$.)} For every fixed $0 < \varepsilon < 1$,
\[
  t_N(\varepsilon) = \Theta_\varepsilon(N^2).
\]
Moreover, for every fixed $0 < S < \infty$,
\begin{equation}\label{eq:strict-finite-S}
  0 < \liminf_{N\to\infty} d_N(S N^2) \le \limsup_{N\to\infty} d_N(S N^2) < 1,
\end{equation}
and there is no cutoff along any subsequence of $N$.
\end{enumerate}
\end{theorem}

The endpoint limits can be read off directly for fixed interior reservoirs at $\alpha = 1$ and in the closed maximal-current sector for $1/2 \le \alpha < 1$. They also describe perturbations at the critical scale.
\begin{itemize}
\item \emph{All fixed interior reservoirs at $\alpha = 1$.} The limits $D_0 \to d_0 = \gamma(1/2 - L)$ and $D_1 \to d_1 = \gamma(R - 1/2)$ are finite (of arbitrary sign, including the shock-side ordering $L < 1/2 < R$). Since $a \sim 2\gamma N^{-1/2}$ and the gap error in Lemma~\ref{lem:spectrum} is polynomially small, the cutoff center is $N^2\log N/(2g) + O(N^2)$ with optimal window $N^2$.
\item \emph{Closed maximal-current sector $L \ge 1/2 \ge R$ for $1/2 < \alpha < 1$.} For fixed densities, $d_0$ is $0$ if $L = 1/2$ and $-\infty$ if $L > 1/2$, while $d_1$ is $0$ if $R = 1/2$ and $-\infty$ if $R < 1/2$. The cutoff center is $(\alpha - 1/2)N^2\log N/g + O(N^2)$, where $g$ equals $\pi^2/2$, $\pi^2$, or $3\pi^2/2$ according to whether zero, one, or two of the reservoir inequalities are strict. In particular, at the half reservoirs $L = R = 1/2$, the center is $(2\alpha - 1)N^2\log N/\pi^2 + O(N^2)$.
\item \emph{Critical scale $\alpha = 1/2$.} Part~(2) covers the closed maximal-current sector $L \ge 1/2 \ge R$ with fixed densities as well as critical reservoir perturbations $L_N = 1/2 + c_L N^{-1/2} + o(N^{-1/2})$ and $R_N = 1/2 + c_R N^{-1/2} + o(N^{-1/2})$ for any fixed $c_L, c_R \in \R$, yielding finite Robin parameters $d_0 = \gamma^2/4 - \gamma c_L$ and $d_1 = \gamma^2/4 + \gamma c_R$.
\end{itemize}

Ferrari and Schmid~\cite[Theorem~1.2]{FS26} use right rate $1$ and left rate $\widehat{q}_N = e^{-\psi N^{-\kappa}}$, with $\psi > 0$ fixed, $\kappa = 1/2$ and $L_N, R_N = 1/2 + O(N^{-1/2})$. They prove $N^2\log^{-1} N \lesssim t_{\mathrm{mix}}^N(\varepsilon) \lesssim N^2\log^3 N$. Immediately after their equation~(1.13) they conjecture that the mixing time has order $N^2$.

\begin{corollary}[Resolution of the Ferrari--Schmid critical-order conjecture]\label{cor:fs-conjecture}
Consider the open ASEP of~\cite[Theorem~1.2]{FS26} with right bulk jump rate $1$, left bulk jump rate $\widehat{q}_N = e^{-\psi N^{-\kappa}}$ at $\kappa = 1/2$ ($\psi > 0$), and Liggett boundary reservoirs with effective densities $L_N = 1/2 + c_L N^{-1/2} + o(N^{-1/2})$ and $R_N = 1/2 + c_R N^{-1/2} + o(N^{-1/2})$ (or fixed $L \ge 1/2 \ge R$ in $[\ell, 1-\ell]$). For every fixed $0 < \varepsilon < 1$, its total-variation mixing time satisfies $t_{\mathrm{mix}}^N(\varepsilon) = \Theta_\varepsilon(N^2)$, with $0 < \liminf_N d_N(SN^2) \le \limsup_N d_N(SN^2) < 1$ for every fixed $S > 0$ and no cutoff along any subsequence.
\end{corollary}

\begin{proof}
Let $c_N=1+\widehat q_N\in(1,2)$. If $\widehat Q$ denotes the generator in~\cite{FS26}, then $Q=\widehat Q/c_N$ has bulk rates $p_N = (1 + \widehat{q}_N)^{-1}$ and $q_N = \widehat{q}_N(1 + \widehat{q}_N)^{-1}$ with $p_N + q_N = 1$. From left to right, listing injection before removal at each end, the rates become $p_N L_N,q_N(1-L_N),q_N R_N,p_N(1-R_N)$. In particular the reservoir densities do not change. The new bias is
\[
  b_N = p_N - q_N = \frac{1 - \widehat{q}_N}{1 + \widehat{q}_N}
      = \tanh\!\Bigl(\frac{\psi}{2}N^{-\kappa}\Bigr)
      = \frac{\psi}{2\sqrt{N}} + O(N^{-3/2}) \qquad (\kappa = 1/2),
\]
which obeys~\eqref{eq:bias-scaling} with $\alpha = 1/2$, $\gamma = \psi/2$, and $\eta = 1$. In fact $\lambda_N = \log(p_N/q_N) = \psi N^{-1/2}$ and $a_N = \psi$ exactly. The endpoint limits are $D_0 \to \psi^2/16 - (\psi/2)c_L$ and $D_1 \to \psi^2/16 + (\psi/2)c_R$. For fixed reservoirs the limit at an equality endpoint is $\psi^2/16$ and at a strict endpoint it is $-\infty$.

Since changing the clock preserves the invariant law, $\widehat d_N(u)=d_N(c_Nu)$, so $\widehat t_N(\varepsilon)=t_N(\varepsilon)/c_N$. For each fixed $S>0$, monotonicity gives $d_N(2SN^2)\le\widehat d_N(SN^2)\le d_N(SN^2)$. Theorem~\ref{thm:main}(2) gives both strict bounds, and the time change cancels in ratios of mixing times.
\end{proof}

The same conclusion holds if both deviations from the half reservoirs are only $O(N^{-1/2})$. Indeed, every subsequence has a further subsequence on which both rescaled deviations converge. A failure of either strict bound at fixed $S$, or a mixing-time ratio $t_N(\varepsilon)/N^2$ tending to zero or infinity, would persist on such a further subsequence. The same argument rules out a cutoff subsequence.

\subsection{What the discrepancy bounds measure}\label{subsec:overview}

Table~\ref{tab:regimes} separates the regimes in which we determine the mixing time from those in which we give only a lower bound. In the first two rows the limiting gap can replace the discrete gap because the error for fixed reservoirs is polynomially small.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Reservoir regime & Physical mixing time & TV cutoff & Result \\
\midrule
$\alpha = 1$, all $L, R \in (0,1)$ & $N^2\log N/(2g) + O_\varepsilon(N^2)$ & Yes (opt.\ $N^2$) & Thm.~\ref{thm:main}(1) \\
$1/2 < \alpha < 1$, $L \ge \tfrac{1}{2} \ge R$ & $(\alpha - \tfrac{1}{2})N^2\log N/g + O_\varepsilon(N^2)$ & Yes (opt.\ $N^2$) & Thm.~\ref{thm:main}(1) \\
$\alpha = 1/2$, $L \ge \tfrac{1}{2} \ge R$ or $\tfrac{1}{2} + O(N^{-1/2})$ & $\Theta_\varepsilon(N^2)$ & No (any subseq.) & Thm.~\ref{thm:main}(2) \\
$0 < \alpha < 1/2$, $L = R = \tfrac{1}{2}$ & $\Omega_\varepsilon(N^{3/2}/b)$ ($N^{3/2+\alpha}$ in~\cite{FS26}) & Open here & Thm.~\ref{thm:subcrit} \\
Remaining cases, $0 < \alpha < 1$ & $\Omega(N/b)$ & Open here & Thm.~\ref{thm:transport} \\
\bottomrule
\end{tabular}
\caption{Physical time scales for fixed reservoirs, with the indicated perturbations also allowed in the critical row. The last two rows give lower bounds only. We do not address the full classification in the low-density, high-density and coexistence regimes for $\alpha < 1$ and in the remaining maximal-current regimes below $\alpha = 1/2$. We do not identify a limiting total-variation profile.}\label{tab:regimes}
\end{table}

Three different quantities explain the losses incurred by some natural approaches to the upper bound. The first optimizes over all couplings at a fixed time. The second requires a drift inequality in every local environment. The third concerns the deterministic part of the height evolution.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Optimal first moment of occupation distance (Theorem~\ref{thm:obs-first-moment}).} The worst pair of time-$u$ laws for the minimum expected Hamming distance $\cD_N(u)$ comes from full and empty starts. Under the main theorem's hypotheses, its threshold $T_D(\delta)$ exceeds $t_N(\varepsilon)$ by $(N^2\log N)/(2g_*) + O_{\delta,\varepsilon}(N^2)$ for $1/2 < \alpha \le 1$, and satisfies $T_D(\delta) = \Theta_\delta(N^2\log N)$ at $\alpha = 1/2$ despite $t_N(\varepsilon) = \Theta_\varepsilon(N^2)$.
\item \emph{Uniform local additive costs (Theorem~\ref{thm:obs-local}).} The best exponential decay rate for additive site costs uniform over backgrounds, even with time-dependent weights, is $\kappa_N \sim 2b^2 (p/q)^{-N/2}$ for $0 < \alpha < 1$ (and $\kappa_N \asymp N^{-2}$ at $\alpha = 1$), so the waiting time grows exponentially in $Nb$ throughout $0 < \alpha < 1$.
\item \emph{Deterministic height relaxation below criticality (Theorem~\ref{thm:obs-splitting}).} For $L = R = 1/2$ and $0 < \alpha < 1/2$, the spectral gap $g_*$ of the height matrix $H$ collapses as $g_*/N^2 \sim b^4 (1-b^2)^{N/2}$, giving a superpolynomial relaxation time below $\alpha = 1/2$.
\end{itemize}

Below criticality the last obstruction suggests looking for a different observable. For $L = R = 1/2$ and $0 < \alpha < 1/2$ we subtract the forward and reversed compensators of the boundary current. This gives $\lim_{\tau\downarrow 0}\liminf_N d_N(\tau N^{3/2}/b) = 1$ and hence $t_N(\varepsilon) \ge c_\varepsilon N^{3/2}/b$. Ferrari and Schmid~\cite[Theorem~1.1]{FS26} already obtained the matching order $N^{3/2+\kappa}$ for $0 < \kappa < 1/2$ under their bias scaling. Our contribution here is an independent proof of the lower bound.

For arbitrary fixed reservoirs, averaging the flux in space and time gives $d_N(TN/b) \to 1$ for $0 < T < T(m)$ throughout $0 < \alpha < 1$. The last section gives rational enclosures for finite chains.

\subsection{Related work}\label{subsec:related}

Gantert, Nestoridi, and Schmid~\cite{GNS23} proved pre-cutoff for symmetric exclusion with open boundaries and studied the phase dependence of mixing for fixed asymmetry. Salez~\cite{Sal23} gave a general cutoff criterion for reversible exclusion with reservoirs. Tran~\cite{Tra24} proved cutoff with a diffusive window for the nonreversible open symmetric simple exclusion process. On a closed segment, Labb\'e and Lacoin~\cite{LL20} determined mixing times and cutoff for weakly asymmetric simple exclusion (WASEP). Two reservoirs break particle conservation and change the spectral problem for the cutoff center.

He and Schmid~\cite{HS24} obtained a mixing profile for ASEP with one open boundary. Schmid and Yang~\cite{SY24} studied stationary laws and mixing in the presence of light particles. For two open boundaries at the triple point, Ferrari and Schmid~\cite{FS26} considered weak asymmetry $\widehat{q}_N = e^{-\psi N^{-\kappa}}$. The logarithmic gap in their estimates occurs at $\kappa = 1/2$. A different question, the approximation of the stationary law $\pi_N$ in total variation, is treated by Schmid and Yang~\cite{SY26a,SY26b,SY26c} in the shock region, on the coexistence line and in the fan region.

The discrete Hopf--Cole transform also underlies the convergence of open ASEP to the open Kardar--Parisi--Zhang (KPZ) equation. Corwin and Shen~\cite{CS18} and Parekh~\cite{Par19} obtained such limits by estimating the heat kernel and the martingale in the transformed equation. Corwin and Knizel~\cite{CK24} and Barraquand, Corwin, and Yang~\cite{BCY24} constructed stationary measures for the open KPZ equation and related strip polymers. Liao, Yang, and Zhang~\cite{LYZ26} constructed the open KPZ fixed point. At $\alpha = 1$, Bertini, Landim, and Mourragui~\cite{BLM09} studied dynamical large deviations for boundary-driven WASEP, and Gon\c{c}alves, Landim, and Milan\'es~\cite{GLM17} studied nonequilibrium fluctuations.

We work directly at finite $N$, allowing the initial mass to concentrate at an endpoint. For the subcritical lower bound we derive the necessary identities from the Askey--Wilson representation of Uchiyama, Sasamoto, and Wadati~\cite{USW04}.

\section{From occupations to the height equation}\label{sec:basics}

We shall use two orders on the same process. Ordering occupations gives a comparison with product laws and will later identify the smallest possible mean discrepancy. To couple arbitrary initial conditions we shall instead order the height paths, keeping track of the boundary currents in their vertical displacement.

Throughout Sections~\ref{sec:basics}--\ref{sec:lower}, constants denoted by $c, C > 0$ may change from line to line and depend on the fixed parameters in Theorem~\ref{thm:main}. Any further dependence is indicated explicitly. Estimates hold for all sufficiently large $N$. Unless physical time is specified, $t$ denotes time in diffusive units of $N^2$.

We write $n = N+1$, $\langle f, h\rangle = n^{-1}\sum_{i=0}^N f_i h_i$, $\|f\|_r = (n^{-1}\sum_{i=0}^N |f_i|^r)^{1/r}$ for deterministic vectors on $\{0,\ldots,N\}$, and $\|X\|_{L^r} = (\E|X|^r)^{1/r}$ for random variables.

\begin{lemma}[Chain basics]\label{lem:chain}
The invariant law $\pi_N$ is unique, convergence to $\pi_N$ holds from every initial state, and $\pi_N$ is stochastically sandwiched between the Bernoulli product laws of parameters $\min(L,R)$ and $\max(L,R)$.
\end{lemma}

\begin{proof}
We use independent clocks for the directed arrows and boundary events, each acting only when allowed. A clock of rate $r$ can be thinned to rate $r' \le r$ by accepting each ring independently with probability $r'/r$. On an interval of length $h$, the probabilities of zero and one ring are $1 - rh + O(h^2)$ and $rh + O(h^2)$, and the probability of two or more is $O(h^2)$. These expansions give the generator and hence the matrix exponential for the transition kernel.

Every configuration can be emptied by moving particles to the left and removing them at site~$1$. Reversing such a sequence builds any prescribed configuration. Each finite sequence of rings can be realized in disjoint subintervals with all other clocks silent. Thus at time~$1$ all transition probabilities have a common positive lower bound for fixed system size. Removing a uniform component of mass $\delta > 0$ from each row leaves $(1-\delta)$ times a stochastic matrix. Since stochastic matrices contract the $\ell^1$ norm of signed measures, iteration gives a unique invariant law $\pi_N$ and geometric convergence at integer times. The semigroup property extends invariance and convergence to continuous time and makes $d_N(u)$ nonincreasing in $u$.

We will also use maximal couplings. The sum of the pointwise minima of two laws equals $1$ minus their total-variation distance. Matching this common mass and sampling the residuals independently attains equality in the coupling bound.

For equal reservoirs $L = R = r$, dividing incoming minus outgoing probability flux by the Bernoulli$(r)$ product weight of a state yields $b(\eta_{i+1} - \eta_i)$ from each interior bond, $b(\eta_1 - r)$ from the left reservoir, and $b(r - \eta_N)$ from the right reservoir. These sum to zero, so Bernoulli$(r)$ is invariant.

A shared directed interior arrow preserves coordinatewise order, because a jump blocked in only one copy either fills a discrepancy at the blocking site or departs from a discrepancy. The same check holds for joint boundary resets with larger injection and smaller removal at higher reservoir density. We start three ordered processes with reservoir pairs $(\min,\min)$, $(L,R)$, and $(\max,\max)$. Common arrows and nested boundary clocks keep them ordered. Any subsequential limit of their joint laws at integer times yields the claimed comparison.
\end{proof}

For later use, consider clocks of total rate $R_0$. The first waiting time has survival function $e^{-R_0 t}$, and the joint density of a ring of type $i$ at a given time is $r_i e^{-R_0 t}$. The clocks then restart independently. Integrating over $k$ ordered times in $[0,T]$, including the final no-ring probability, gives the Poisson probability $e^{-R_0 T}(R_0 T)^k/k!$ since the ordered $k$-simplex has volume $T^k/k!$.

Thinning gives the same construction for bounded state-dependent rates. For a predictable jump contribution, its expected sum equals the expected integral of the contribution against its accepted rate. Indeed, conditionally on the history at a potential ring, both expectations up to the next potential ring integrate the same function against $e^{-R_0 t} r_i\,dt$ times the acceptance probability. Summing over the successive intervals proves the identity. Conditioning at any earlier time gives the martingale property after compensation. For the stopped sums below one can first bound the ring count and then sum the absolutely convergent series. For a time-dependent test function the ordinary time derivative adds to the jump drift.

To retain the boundary currents we lift the process to a height function on $\{0,\ldots,N\}$ by $h_i - h_{i-1} = \eta_i - 1/2$ for $1 \le i \le N$, up to a free vertical shift. A right bulk jump across bond $\{i,i+1\}$ decreases $h_i$ by $1$ and a left jump increases $h_i$ by $1$. Left injection decreases $h_0$ by $1$ and right removal decreases $h_N$ by $1$, with the reverse changes for left removal and right injection. For $Z_i = \exp(\lambda h_i)$ the conditional drift in physical time is $AZ$ with
\[
  A = N^{-2} H - (1 - 2s) I.
\]
Indeed, $p(e^{-\lambda} - 1) = -b$ and $q(e^{\lambda} - 1) = b$ yield interior relative drift $b(\eta_{i+1} - \eta_i)$, while $s Z_{i-1}/Z_i = p - b\eta_i$ and $s Z_{i+1}/Z_i = q + b\eta_{i+1}$. At the two ends, the rows of $AZ$ are $s Z_1 - (q + bL) Z_0$ and $s Z_{N-1} - (p - bR) Z_N$, matching $H$ in~\eqref{eq:H-def} including both boundary corrections.

Let $E_0$ be the largest eigenvalue of $H$ and $\phi > 0$ its eigenvector normalized to $\|\phi\|_2 = 1$ (established in Lemma~\ref{lem:spectrum} below). Put
\[
  G = \diag(\phi)^{-1}(H - E_0 I)\diag(\phi), \qquad
  P_t = \exp(t G), \qquad
  \mu(f) = \langle \phi^2, f\rangle.
\]
After dividing $Z_i$ by $\phi_i$, multiplying by a common positive constant and by $\exp((N^2(1-2s) - E_0)t)$, and passing to diffusive time $t = u/N^2$, we denote the resulting field by $z_i(t)$. Then
\begin{equation}\label{eq:sde-z}
  dz = G z\,dt + dM, \qquad
  z(t) = P_t z(0) + \int_0^t P_{t-r}\,dM(r),
\end{equation}
where $M_i$ is the sum of jumps at index $i$ minus their integrated conditional rates times jump sizes, with no simultaneous jumps at distinct indices. Its jump sizes are bounded in absolute value by $C a z_i(t-)/\sqrt{N}$ and its scaled jump rates by $C N^2$. Conditioning on the next ring establishes the zero conditional drift of $M$, and multiplying by $\exp(-tG)$ gives the mild form~\eqref{eq:sde-z}. For fixed $N$ on bounded time intervals, every power of $z$ has finite expectation because the ring count is dominated by a Poisson variable of finite mean and each jump alters $z$ by a bounded multiplicative factor. This justifies the moment calculations below.

\section{The height spectrum and the relative heat kernel}\label{sec:det}

The ground state can become small at an endpoint as the boundary condition approaches Dirichlet. Dividing a heat-kernel bound by the minimum of the ground state would then lose uniformity in the size of the segment. We first estimate the ground state down to the boundary and then keep these endpoint factors in the spectral projections.

\begin{lemma}[Spectrum of the height operator]\label{lem:spectrum}
Let $E_0 > E_1 > \cdots > E_N$ denote the eigenvalues of $H$ in decreasing order, $g_k = E_0 - E_k$, and $e_0, \ldots, e_N$ real orthonormal eigenvectors in the average norm $\|\cdot\|_2$, chosen with $\phi = e_0 > 0$ and $\psi = e_1$ positive at $0$. Under the hypotheses of Theorem~\ref{thm:main},
\[
  |E_0| \le C, \qquad
  c k^2 \le g_k \le C k^2 \;\; (k \ge 1), \qquad
  g_2 - g_1 \ge c,
\]
\[
  \phi_i \asymp \min\bigl(B_0^{-1} + i/N,\, B_1^{-1} + (N-i)/N\bigr), \qquad
  \|\psi\|_\infty \le C,
\]
where $B_j = 1 + |D_j|$ and $\asymp$ denotes two-sided bounds up to fixed positive factors. Both $\phi$ and $\psi$ have bounded Lipschitz constants in $x = i/N$, and $\psi_0/\phi_0 - \psi_N/\phi_N \ge c$. Moreover, $g_* = g_1$ converges to the continuum gap $g > 0$ of~\eqref{eq:continuum-robin} with error
\[
  |g_* - g| = O\Bigl(N^{-1} + |s - \tfrac{1}{2}|
  + \sum_{d_j > -\infty}|D_j - d_j|
  + \sum_{d_j = -\infty} B_j^{-1}\Bigr).
\]
\end{lemma}

\begin{proof}
We first bound the positive part of the boundary form in terms of the Dirichlet energy $\cE(f) = N^2 n^{-1}\sum_{i < N}(f_{i+1} - f_i)^2$. For any $i, j$, Cauchy--Schwarz gives $|f_i - f_j|^2 \le 2|i - j|\cE(f)/N$. Averaging $|f_i|^2 \le 2|f_j|^2 + 2|f_i - f_j|^2$ over $|j - i| \le N h$ for $0 < h \le 1$ (a set of at least $Nh$ points) yields $\|f\|_\infty^2 \le C h^{-1}\|f\|_2^2 + 4 h\cE(f)$. Since only positive endpoint potentials $D_j$ reduce $-\langle f, Hf\rangle$ and these are bounded above, choosing $h$ sufficiently small absorbs them and yields
\begin{equation}\label{eq:energy-coercive}
  c\cE(f) - C\|f\|_2^2 \le -\langle f, Hf\rangle.
\end{equation}

By the min--max principle, the $k$-th eigenvalue of a symmetric matrix in increasing order, counting from zero, is the minimum over $(k+1)$-dimensional subspaces of the maximum Rayleigh quotient. For $\cE$ the eigenvalues are $4 N^2 \sin^2(\pi k / (2n))$, with eigenvectors $\cos(\pi k(i + 1/2)/n)$. These eigenvalues are comparable to $k^2$, so the lower form bound gives $c k^2 - C \le -E_k$.

For the converse bound, when $k + 2 \le N$ we intersect the span of the first $k+3$ cosine modes with the constraints $f_0 = f_N = 0$. This leaves a space of dimension at least $k+1$ on which the endpoint terms vanish. The final two indices are covered by $\cE(f) \le 4N^2\|f\|_2^2$ and $|D_j| \le C\sqrt{N}$. Thus $-E_k \le C(k+1)^2$.

The left boundary equation and the interior recurrence determine every eigenvector from $f_0$, proving simplicity. Replacing $e_0$ by $|e_0|$ cannot decrease $\langle f, Hf\rangle$, so we may take $\phi \ge 0$. A zero would force all neighboring entries to vanish, which proves $\phi > 0$.

To pass to the limit we normalize the left boundary data so that even a diverging negative potential gives a finite initial slope. For a real spectral parameter $E$, let $f_0 = B_0^{-1}$ and $v_i = N(f_i - f_{i-1})$, and propagate by
\[
  s v_1 = (E/N - D_0)f_0, \qquad f_1 = f_0 + v_1/N, \qquad
  s v_{i+1} = s v_i + E f_i/N, \qquad f_{i+1} = f_i + v_{i+1}/N
\]
for $1 \le i < N$. Write $a_j' = \lim B_j^{-1}$ and $b_j' = \lim D_j/B_j$, so $(a_j', b_j') = (0, -1)$ when $d_j = -\infty$. The right boundary residual $B_N(E) = (s v_N + (E/N - D_1)f_N)/B_1$ converges, together with its first derivative, uniformly on every bounded real interval, to $B(E) = \frac{1}{2}a_1' f'(1) - b_1' f(1)$, where $f'' = 2Ef$ with $f(0) = a_0'$ and $f'(0) = -2b_0'$.

To see the rate, write the solution $(f, f')$ using the matrix exponential of $(f', v') = (v, 2Ef)$. Its first two $E$-derivatives are bounded on compact intervals. Taylor expansion over one step gives errors $O(N^{-2} + |s - 1/2|/N)$ for the solution and its $E$-derivative. The initial and terminal coefficients contribute the boundary errors in the lemma. The bound $(1 + C/N)^N \le e^C$ on the growth of these errors gives the asserted rate.

At a real root $E$ of $B$ we have $(f(1), f'(1)/2) = c_E(a_1', b_1')$, where $c_E \ne 0$ by uniqueness backwards from the right end. With a dot denoting $\partial_E$, integration of $\frac{1}{2}(f\dot{f}' - f'\dot{f})' = f^2$ gives $c_E B'(E) = \int_0^1 f^2 > 0$. Thus each root has a neighborhood on which $B'$ has constant nonzero sign and $B$ changes sign. For large $N$ the discrete residual $B_N$ has exactly one root in this neighborhood, with the stated error by the mean value theorem.

Conversely every bounded limit of discrete roots is a root of $B$. The first three discrete eigenvalues are bounded by the form estimates. Two of them cannot tend to the same simple root, and any larger root of $B$ would also attract a discrete eigenvalue. This identifies the three limits in order and gives $g_2 - g_1 \ge c$. The same argument for the finitely many low modes left by the form bounds proves $c k^2 \le g_k \le C k^2$.

After $\|\cdot\|_2$-normalization, the first two eigenvectors and their discrete slopes converge uniformly on the mesh to the normalized continuum eigenfunctions and their derivatives by the recurrence and Riemann summation. The nonnegative top continuum solution cannot vanish in $(0,1)$ or at a finite Robin endpoint by uniqueness at a zero minimum, and at a Dirichlet endpoint it has strictly positive inward derivative. At the right endpoint, $B_1 f_N \to c_E$ before normalization (directly from the right equation when $B_1 \to \infty$, and by uniform convergence when $B_1$ is bounded), so the endpoint values of $\phi$ are comparable to $B_j^{-1}$. Summing uniformly positive inward slopes near any Dirichlet end and applying uniform positivity away from Dirichlet ends yields the shape bound for $\phi$.

At the second root, $B'$ has opposite sign to its sign at the first root by consecutive simple crossings, so the second continuum solution has negative $c_E$, giving $\psi_0/\phi_0 - \psi_N/\phi_N \ge c$.

When each limiting boundary condition is Neumann or Dirichlet, $f'' = 2Ef$ has eigenvalues $-\pi^2(k + \delta)^2/2$ ($k \ge 0$) with $\delta = 0, 1/2, 1$ for zero, one, or two Dirichlet ends, respectively. Finally, $1/2 - s = b^2/(2(1 + \sqrt{1-b^2}))$ and $\lambda = 2b + O(b^3)$. In every fixed-reservoir specialization of Theorem~\ref{thm:main} with $a \to 0$, the gap error is polynomially small, so multiplying by $\log N$ preserves an $O(1)$ error.
\end{proof}

Because $H\phi = E_0\phi$, the rows of $G$ sum to zero and its off-diagonal entries are $N^2 s\,\phi_j/\phi_i > 0$ at adjacent sites. Thus $P_t$ is Markov and $\mu$ is reversible for $P_t$ by symmetry of $H$. The following ratio estimate will let us round comparison profiles to legal height paths. Since consecutive ratios of the raw height exponential lie in $[e^{-\lambda/2}, e^{\lambda/2}]$ and this constraint is preserved by positive averaging, taking $t \to \infty$ in the spectral expansion of $\E Z(t)$ yields
\begin{equation}\label{eq:phi-ratio}
  e^{-\lambda/2} \le \frac{\phi_{i+1}}{\phi_i} \le e^{\lambda/2}.
\end{equation}
To state the smoothing estimates, denote by $K_t(i,j)$ the kernel of $P_t$ against average measure $n^{-1}$ (so $(P_t f)_i = n^{-1}\sum_j K_t(i,j) f_j$), set $S_t(i,j) = K_t(i,j)/\phi_j^2$, and put $U_k = e_k/\phi$. Then
\[
  S_t(i,j) = \sum_{k=0}^N e^{-g_k t} U_k(i) U_k(j), \qquad U_0 = \mathbf{1}.
\]
Set $l(t) = 1 + (t + N^{-2})^{-1/2}$ and $x_{ij} = |i - j|/N$.

\begin{lemma}[Relative heat estimates]\label{lem:heat}
Uniformly in $N$ (including when one or both limiting boundaries are Dirichlet):
\begin{enumerate}
\item For all $t \ge 0$ and $0 \le i,j \le N$,
\[
  0 \le K_t(i,j) \le C l(t), \qquad 0 \le S_t(i,j) \le C l(t)^3.
\]
\item For $t \ge 1$, $S_t - 1$ is bounded in supremum and in Lipschitz constant (in the first scaled coordinate $i/N$) by $C e^{-g_* t}$; after also subtracting $e^{-g_* t} U_1 \otimes U_1$, the bound improves to $C e^{-g_2 t}$.
\item For $F = K - \mathbf{1} \otimes \phi^2$ integrated over $(0,\infty)$, or $F = K$ integrated over $(0,T)$ for fixed $T > 0$,
\begin{equation}\label{eq:heat-diff}
  \int \|F_r(i,\cdot) - F_r(j,\cdot)\|_2^2\,dr \le C x_{ij}^{1/12},
\end{equation}
and $\int_0^t \|K_r(i,\cdot)\|_2^2\,dr \le C_T \sqrt{t}$ for $0 < t \le T$.
\item The Markov walk $X_t$ with transition semigroup $P_t$ satisfies $\E_i x_{i X_t}^2 \le C t$. Moreover, for any sufficiently small fixed $t > 0$, any subinterval of $[0,1]$ of length at least $8\sqrt{t}$, and any starting point within $\sqrt{t}$ of that subinterval, the probability that $X_t/N$ lies in the subinterval at time $t$ is at least $c > 0$, independent of $t$ for all sufficiently large $N$ depending on $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Spectral projections.} The projection onto a band of low frequencies carries a factor of the ground state near a Dirichlet endpoint. To see this, fix $1 \le V \le C_0 N^2$ and let $f$ with $\|f\|_2 = 1$ lie in the span of modes with $g_k \le V$. By~\eqref{eq:energy-coercive}, $\cE(f) \le C V$, and the local averaging estimate from Lemma~\ref{lem:spectrum} with $h = V^{-1/2}$ gives $\|f\|_\infty \le C V^{1/4}$. The discrete slopes $v_i = N(f_i - f_{i-1})$ have $\|v\|_2^2 \le C V$, and the interior eigen-equation with $\|Hf\|_2 \le C V$ yields $n^{-1}\sum N^2(v_{i+1}-v_i)^2 \le C V^2$. Applying the same local averaging bound to $v$ gives $\|v\|_\infty \le C V^{3/4}$.

Within this span we also have $\|Hf\|_\infty \le C V^{5/4}$, so the endpoint equations imply $|D_j f_{jN}| \le C(V^{3/4} + V^{5/4}/N) \le C' V^{3/4}$. Integrating slopes from the nearer endpoint and using Lemma~\ref{lem:spectrum} yields
\[
  \sum_{g_k \le V} e_k(i)^2 \le C \min\bigl(V^{1/2},\, \phi_i^2 V^{3/2}\bigr)
\]
by maximizing $|f_i|^2$ over unit vectors in the span. We take $C_0$ large enough to cover all modes at $V = C_0 N^2$. For $t \ge N^{-2}$, sum up to $V = \max(1, 1/t)$ and over dyadic shells $(2^j V, 2^{j+1} V]$ with factors at most $e^{-2^j}$. For $t < N^{-2}$ the full-span bound suffices. Cauchy--Schwarz implies that the average kernel $A_t(i,j)$ of $\exp(t(H - E_0 I))$ obeys
\[
  0 \le A_t(i,j) \le C l(t)\min\bigl(1,\, \phi_i l(t)\bigr)\min\bigl(1,\, \phi_j l(t)\bigr),
\]
where nonnegativity follows by adding a large multiple of $I$ and expanding the exponential. Since $K_t(i,j) = A_t(i,j)\phi_j/\phi_i$, the $S_t$ bound is immediate, as is the $K_t$ bound whenever $\phi_j l(t) \le 1$ or $\phi_j \le 2\phi_i$.

\emph{An off-diagonal estimate before conjugation.} We first show $A_t(i,j) \le C/x_{ij}$ for $0 < t \le 1$ and $i \ne j$. For the free reflecting semigroup $\exp(t N^2 s\Delta)$, the cosine expansion bounds the average kernel by $C l(t)$, and its mean squared scaled displacement is at most $2 s t$ because the generator of $(j - i)^2/N^2$ is at most $2s$ everywhere (including endpoints). Splitting at time $t/2$ according to which half traverses distance at least $x_{ij}/2$ gives $C l(t)\min(1, t/x_{ij}^2) \le C'/x_{ij}$.

For the perturbed semigroup, discarding negative endpoint potentials yields an entrywise upper bound (seen by shifting both matrices and comparing powers). The kernel with only the positive endpoint potentials still satisfies the bound $C l(t)$ by~\eqref{eq:energy-coercive} and the spectral projection argument above. Testing the constant vector bounds the top eigenvalue from below in this case. In Duhamel's formula comparing the perturbed and free semigroups, the positive endpoint terms contribute at most $C\int_0^t l(r) l(t-r)\,dr \le C'$ (coefficients $O(N)$ carry average weight $1/n$), and the bounded scalar shift $-E_0 t$ is harmless, establishing $A_t(i,j) \le C/x_{ij}$.

The only difficulty in conjugating this kernel occurs when $\phi_j > 2\phi_i$ and $\phi_j l(t) > 1$. For $t \le 1$, bounded slopes of $\phi$ and $\min \phi \ge c/\sqrt{N}$ yield an intermediate site $k$ between $i$ and $j$ with $0.6\phi_j \le \phi_k \le 0.8\phi_j$ and $x_{kj} \ge c\phi_j$. Any trajectory of the $G$-walk from $i$ to $j$ must first hit $k$. Conditioning on that hitting time (the strong Markov property for exponential clocks) yields
\[
  K_t(i,j) \le \sup_{0 \le r \le t} K_r(k,j) \le C/\phi_j \le C l(t).
\]
For $t \ge 1$, the bound on $S_t$ already gives $K_t \le C$. This completes item~(1).

\emph{Spatial differences.} The projection bound yields $\|U_k\|_\infty \le C(1+k)^{3/2}$. Multiplying $G U_k = -g_k U_k$ by $\phi^2$ and summing from $0$ to $i$ gives
\[
  s N^2 \phi_i \phi_{i+1}\bigl(U_k(i+1) - U_k(i)\bigr) = -g_k \sum_{j \le i} \phi_j^2 U_k(j).
\]
For $i \le N/2$, Lemma~\ref{lem:spectrum} gives $\max_{j \le i}\phi_j \le C\phi_i$. For $i > N/2$ we sum from the right instead. Thus $U_k$ has scaled Lipschitz constant at most $C(1+k)^{7/2}$. The spectral series yields item~(2) and, for $0 < t \le 1$, a scaled Lipschitz bound $C t^{-3}$ for $S_t$ (since $\sum_{k\ge 0}(1+k)^5 e^{-c k^2 t} \le C t^{-3}$).

The integrated squared row norm follows from $K_r \le C l(r)$ and unit row average. Splitting~\eqref{eq:heat-diff} at $r = x_{ij}^{1/6}$ for $i \ne j$ gives $O(x_{ij}^{1/12})$ on $[0, x_{ij}^{1/6}]$ and $O(x_{ij}^2 \int_{x_{ij}^{1/6}}^1 r^{-6}\,dr) = O(x_{ij}^{7/6})$ on $[x_{ij}^{1/6}, 1]$, with exponential decay on $[1,\infty)$.

\emph{Displacement and local spreading.} For the $G$-walk, the generator of $x_{ij}^2$ at site $j$ is bounded above by a constant. In the interior, the only drift term requiring control is $2s((j-i)/N)\,N(\phi_{j+1} - \phi_{j-1})/\phi_j$, which is bounded away from Dirichlet ends, while near a left Dirichlet end the slope is positive so positivity requires $j > i$ and $(j-i)/N \le j/N \le C\phi_j$ (and symmetrically near a right Dirichlet end). At endpoints a single step increases the square by at most $N^{-2}$ at rate at most $C N^2$. Integrating proves $\E_i x_{i X_t}^2 \le C t$.

For local spreading we need a lower bound for a free walk, which will also be used in Section~\ref{sec:valleys}. For a reflecting simple random walk on $\{0,\ldots,M\}$ with symmetric jump rate in $[1/4, 1]$ at physical time $1 \le u \le M^2$, the transition probability to any site within $c_0\sqrt{u}$ of the start is at least $c_0/\sqrt{u}$. Indeed, the second-moment bound keeps at least half the mass within $2\sqrt{u}$ at time $u/2$, so Cauchy--Schwarz on at most $5\sqrt{u}$ sites makes the diagonal probability at time $u$ at least $c/\sqrt{u}$, while the cosine expansion bounds adjacent kernel differences by $C M^{-2}\sum_{k=1}^M k e^{-c k^2 u/M^2} \le C'/u$.

For the $G$-walk at time $t/2$, the displacement bound and $K_{t/2} \le C/\sqrt{t}$ imply that with probability at least $1/2$, $X_{t/2}/N$ lies within $B\sqrt{t}$ of $i/N$ and at distance at least $\delta\sqrt{t}$ from both endpoints, for fixed large $B$ and small $\delta > 0$ (and $N$ large depending on $t$). In the target interval of length at least $8\sqrt{t}$, we choose a subinterval of length $\sqrt{t}$ at distance at least $\sqrt{t}$ from both domain endpoints and at distance at most $5\sqrt{t}$ from $i/N$.

From any such intermediate point to any target point in this subinterval, the average kernel of the free walk \emph{killed upon hitting $\{0,N\}$} over the remaining time $t/2$ is at least $c/\sqrt{t}$. To prove this, we subdivide $t/2$ into $K$ equal steps of length $v = t/(2K)$, linearly interpolate in space, and allow deviations of at most $c_0\sqrt{v}/8$ at intermediate nodes. We fix $K$ so large that $(B+5)\sqrt{t}/K \le c_0\sqrt{v}/2$ and deviations are at most $\delta\sqrt{t}/2$. Each step then has free average kernel at least $c_0/\sqrt{v}$, while the contribution of paths that hit a boundary is at most $C/(\delta\sqrt{t}) \le c_0/(2\sqrt{v})$ (by conditioning on the first hit and using the off-diagonal bound) once $K$ is enlarged further. Multiplying across $K$ steps and summing over intermediate intervals of average measure at least $c'\sqrt{v}$ gives the lower bound for the killed free walk.

By diagonal conjugation on the interior, the killed $G$-walk kernel equals the killed free kernel multiplied by $e^{-E_0 t/2}$ and the target-to-intermediate ratio of $\phi$. This ratio is bounded below by a positive constant because $\phi$ is at least $c\sqrt{t}$ on the target subinterval and varies by at most $C(B+5)\sqrt{t}$. Summing over the target subinterval completes the proof.
\end{proof}

\section{Noise estimates for concentrated and bounded initial data}\label{sec:noise}

A bound in terms of the largest initial height exponential is of little use for the full or the empty configuration. We start instead with unit mass. The transpose heat kernel smooths this mass before we estimate the noise in the relative heights. Once the noise is small, a second distinction matters over logarithmic times. The mass can fluctuate for the whole time interval, whereas spatial differences are damped by the spectral gap.

Define the discrete H\"older seminorm $[f]_\beta = \max_{i\ne j} |f_i - f_j|/x_{ij}^\beta$ and norm $\|f\|_{C^\beta} = \|f\|_\infty + [f]_\beta$, fixing $\beta = 1/64$. In this section, $m$ denotes any fixed even integer with $m \ge 128$. We pass from moments to probabilities by Markov's inequality $\Prob(X \ge x) \le \E X^r / x^r$ ($X \ge 0, r > 0$).

\begin{lemma}[Compensated jump sums]\label{lem:compensated}
Let $Y_t$ be a sum of predictable jump sizes $J$ against compensated exponential clocks starting from $Y_0 = 0$, with conditional clock-rate measure $d\nu$ bounded by a deterministic rate measure $d\bar{\nu}$. Then
\begin{equation}\label{eq:bdg}
  \|Y_t\|_{L^m}^2 \le C_m \left\{
    \int_0^t \|J\|_{L^m}^2\,d\bar{\nu}
    + \left(\int_0^t \|J\|_{L^m}^m\,d\bar{\nu}\right)^{2/m}
  \right\}.
\end{equation}
\end{lemma}

\begin{proof}
When we apply the clock formula to $Y^m$, compensation cancels the linear term. The remaining drift integrates $(Y_- + J)^m - Y_-^m - m Y_-^{m-1} J$ against $d\nu$. Truncation and the Poisson count bound justify the calculation. Splitting the binomial expansion at $|J| = |Y_-|$ bounds the absolute value of the integrand by $C_m(|Y_-|^{m-2} J^2 + |J|^m)$.

With $U = \sup_{0 \le r \le t}\|Y_r\|_{L^m}$, H\"older's inequality gives $U^m \le C_m U^{m-2} B + C_m D$, where $B$ and $D$ are the two integrals in~\eqref{eq:bdg}. One of the terms on the right must be at least $U^m/2$. The two alternatives give~\eqref{eq:bdg}.
\end{proof}

To separate the mass from the decaying modes, write $\Pi f = \mathbf{1}\mu(f)$ and $I(t) = z(t) - P_t z(0)$.

\begin{lemma}[Diffusive-interval noise bounds]\label{lem:noise}
Normalize $\mu(z(0)) = 1$ in items~(1)--(2).
\begin{enumerate}
\item For $t \ge 1$, $\sup_i \|z_i(t)\|_{L^m} \le C_m e^{C_m t}$. More generally, for every fixed $0 < t_0 \le T$, we have $\bigl\|\|z(t)\|_{C^\beta}\bigr\|_{L^m} \le C_{m,t_0,T}$ uniformly for $t \in [t_0, T]$.
\item When $a \to 0$ as in Theorem~\ref{thm:main}(1), for each fixed $B > 0$ and all $1 \le t \le B\log N$,
\begin{equation}\label{eq:noise-small}
  \|\mu(z(t)) - 1\|_{L^m} \le C_m a\sqrt{1+t}, \qquad
  \bigl\|\|(1-\Pi)I(t)\|_{C^\beta}\bigr\|_{L^m} \le C_m a.
\end{equation}
\item Without mass normalization, if $\|z(0)\|_\infty \le A$, then on $0 \le t \le 1$,
\begin{equation}\label{eq:noise-bdd}
\begin{aligned}
  \sup_i \|z_i(t)\|_{L^m} &\le C_m A, \qquad
  \bigl\|\|I(t)\|_{C^\beta}\bigr\|_{L^m} \le C_m A a, \\
  \sup_i \|I_i(t)\|_{L^m} &\le C_m A a\bigl(t^{1/4} + N^{-1/2 + 1/m}\bigr).
\end{aligned}
\end{equation}
In particular, for every $\delta > 0$,
\begin{equation}\label{eq:noise-vanish}
  \lim_{\tau \downarrow 0} \limsup_{N \to \infty} \sup_{0 \le t \le \tau}
  \Prob\bigl(\|I(t)\|_\infty > \delta A\bigr) = 0.
\end{equation}
The last two estimates of~\eqref{eq:noise-bdd} hold equally for any convolution against compensated clocks obeying the jump-size bound of~\eqref{eq:sde-z}, a constant multiple of its rate bound, and $\sup_{i,\, r \le 1}\|z_i(r)\|_{L^m} \le C A$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first keep both terms of the jump estimate, since on intervals shorter than a single holding time the higher moment can matter. For a convolution against a deterministic average kernel $F_{t-r}$, put $w_i(r) = \|z_i(r)\|_{L^m}^2$. Accounting for time acceleration $N^2$, jump size $O(a z_i/\sqrt{N})$, and average-measure weight $n^{-1}$, Lemma~\ref{lem:compensated} bounds the squared $L^m$ norm at site $i$ by $C_m a^2$ times
\begin{equation}\label{eq:conv-bound}
  \int_0^t \langle F_{t-r}(i,\cdot)^2, w(r)\rangle\,dr
  + \left(N^{3 - 3m/2}\int_0^t \langle |F_{t-r}(i,\cdot)|^m, w(r)^{m/2}\rangle\,dr\right)^{2/m}.
\end{equation}
The same bound applies to spatial differences and projections, with the $m$-th power term retained even on the shortest intervals.

\emph{Smoothing the initial mass.} The useful variable near the initial time is $Y_i = \phi_i^2 z_i$. By symmetry of $S_t$, its linear kernel is the transpose $K_t(j,i)$ and it obeys the same multiplicative jump bound. Set $W_i(r) = \|Y_i(r)\|_{L^m}^2$, $d = 2 - 2/m$, and $V(t) = \sup_{r \le t} \|W(r)\|_{m/2} / l(r)^d$.

The deterministic $Y$ evolution has average mass $1$ and maximum at most $C l(t)$, so its square has spatial $m/2$-norm at most $C_m l(t)^d$. Each row of $K_v$ has the same squared $m/2$-norm bound. Taking spatial $m/2$-norms in~\eqref{eq:conv-bound} for $Y$, the first integral is bounded by
\[
  C_m V(t)\int_0^t l(t-r)^d l(r)^d\,dr \le C_m V(t)\,l(t)^d(t^{1/m} + t),
\]
using $\|W\|_1 \le \|W\|_{m/2}$ and splitting at $t/2$. For the second term, raising to the $m/2$-th power and averaging over the output index bounds the row $m$-th power by $C_m l(t-r)^{m-1}$, yielding
\[
  C_m V(t)\left(N^{3 - 3m/2}\int_0^t l(t-r)^{m-1} l(r)^{m-1}\,dr\right)^{2/m}
  \le C_m V(t) N^{-1} l(t)^d \qquad (t \le N^{m-3}),
\]
since integrating $l(r)^{m-1}$ yields $O_m(N^{m-3} + t)$. The coefficient of the unknown supremum can now be absorbed. Combining the estimates with the deterministic bound via $(x+y)^2 \le 2(x^2+y^2)$ gives the coefficient $C_m a^2(t^{1/m} + t + N^{-1}) \le 1/2$ on a fixed short interval $[0, \tau_m]$, and all the way to $B\log N$ when $a \to 0$ (since $a^2\log N \to 0$).

To recover the pointwise estimates, put $V_1(t) = \sup_{r \le t, i} w_i(r)/l(r)^6$. Lemma~\ref{lem:heat}(1) bounds the deterministic $z$ evolution by $C l(t)^3$. For $0 \le r \le t/2$ there is still time to smooth the initial mass. In~\eqref{eq:conv-bound} we use $S_{t-r}$ acting on $Y$, obtaining $C_m l(t)^6 V(t)(t^{1/m} + t)$ and $C_m l(t)^6 V(t) N^{-1}$ for the two terms.

For $t/2 \le r \le t$ the kernel is singular but the initial mass has already spread. We use $K_{t-r}$ acting on $z$ and the bound $w_i(r) \le C V_1(t) l(t)^6$. The integrated row square is $O(\sqrt{t} + t)$ and the integrated $m$-th power is $O_m(N^{m-3} + t)$. Together these terms contribute at most $C_m V_1(t)(\sqrt{t} + t + N^{-1})$ after division by $l(t)^6$. Shortening $\tau_m > 0$ if necessary to absorb this term gives $V_1(t) \le C_m$ on $[0, \tau_m]$, and up to $B\log N$ when $a \to 0$. For fixed $N$ all the suprema are finite before absorption by the Poisson count bound.

On each subsequent interval the pointwise $L^m$ norms at its left endpoint are bounded. With the origin of time shifted to this endpoint, write $V(t) = \sup_{r \le t, i} w_i(r)$. Positivity and the unit row sums give $\|P_t z(0)\|_{L^m}^2 \le C V(0)$. Over an interval of length $t \le 1$, the first term of~\eqref{eq:conv-bound} is bounded by $C V(t)\sqrt{t}$, and $|K|^m \le (CN)^{m-2} K^2$ bounds the second by $C_m V(t) N^{-1 + 2/m}$. A fixed short step thus multiplies $V(0)$ by at most a constant. Iteration gives the exponential bound from $\tau_m$ onward and the first estimate in~\eqref{eq:noise-bdd}. No independence between the entries at a restart is needed.

\emph{Discrete spatial chaining.} Suppose $\|Y_i - Y_j\|_{L^m} \le A x_{ij}^\sigma$ with $\sigma > \beta + 1/m$. At levels $k = 0, \ldots, \lceil\log_2 N\rceil$, take mesh indices $\lfloor N j 2^{-k}\rfloor$ ($0 \le j \le 2^k$). If $B_k$ is the maximum absolute neighboring increment at level $k$, summing $m$-th powers gives $\|B_k\|_{L^m} \le C A 2^{-k(\sigma - 1/m)}$. For any two sites at distance $x$, choosing the largest $k$ with $2^{-k} \ge x$ separates their left mesh approximations by at most four mesh steps, and nested refinements take at most one step per level for each endpoint. Hence $[Y]_\beta \le C\sum_k 2^{k\beta} B_k$, whose $L^m$ norm sums geometrically. Adding $\|Y_0\|_{L^m}$ controls $\|Y\|_{C^\beta}$.

For bounded $w \le C A^2$, applying~\eqref{eq:conv-bound} to row differences gives $O(A^2 x_{ij}^{1/12})$ from~\eqref{eq:heat-diff} and $O_m(A^2 N^{-1 + 2/m})$ from $|K| \le CN$, hence squared increments $O_m(a^2 A^2 x_{ij}^{1/12})$ since $x_{ij} \ge N^{-1}$. For a single row, the $\sqrt{t}$ and $N^{-1+2/m}$ bounds give the third estimate of~\eqref{eq:noise-bdd}. Since $1/24 > 1/64 + 1/128 \ge \beta + 1/m$, chaining yields the $C^\beta$ estimate of~\eqref{eq:noise-bdd} (also for the generalized noise).

For~\eqref{eq:noise-vanish}, we restrict to $[I(t)]_\beta \le K A$ with arbitrarily small failure probability by taking $K$ large, choose a finite mesh with oscillation error at most $\delta A/2$, and apply the pointwise estimate of~\eqref{eq:noise-bdd} on that mesh.

\emph{The mass and the other modes.} For normalized singular starts at times $t \ge t_0 > 0$, fix $0 < \tau < \min(\tau_m, t_0/2)$ and split the convolution in~\eqref{eq:sde-z} at $\tau$. On $[0,\tau]$, apply~\eqref{eq:conv-bound} to $Y$ with kernels $S_{t-r}$ (for $t \in [t_0, T]$), $S_{t-r} - 1$ (for the projected noise when $t \ge 1$), and $1$ (for the mass). Since $t - r \ge t_0/2$, Lemma~\ref{lem:heat} bounds these kernels and their scaled Lipschitz constants by $C_{t_0}$, giving bounded single-row terms and $O_{m,t_0}(x_{ij}^2)$ differences via $\int_0^\tau l^d \le C_m$ and $N^{3-3m/2}\int_0^\tau l^{m-1} \le C_m N^{-m/2}$.

On $[\tau, t]$, pointwise $L^m$ norms of $z$ are bounded for $\tau\le r\le T$ (and uniformly up to $B\log N$ when $a \to 0$). For $K^\perp = K - \mathbf{1}\otimes\phi^2$, the integrated squared row norm on $(0,\infty)$ is bounded by Lemma~\ref{lem:heat}, and using~\eqref{eq:heat-diff} and $|K^\perp| \le CN$ yields the $C^\beta$ estimates in items~(1) and~(2). For the mass kernel $\phi^2$, the two terms of~\eqref{eq:conv-bound} are $O_m(1+t)$ and $O_m((N^{3-3m/2} t)^{2/m})$, completing~\eqref{eq:noise-small}.
\end{proof}

\section{Entry into comparable height profiles}\label{sec:entry}

The vertical displacement of a height path is arbitrary. For the coupling we need to control the shape that remains after this freedom is removed. In the small-noise regime the spectral gap does this at the cutoff time. At criticality we need only a positive chance of obtaining comparable profiles, but we need it in any prescribed amount of diffusive time.

For a configuration $\eta$, we therefore use the normalized profile
\[
  v(\eta) = \frac{z}{\mu(z)},
\]
which is invariant under vertical height shifts and the deterministic time rescaling in~\eqref{eq:sde-z}. Call $\eta$ \emph{good} with constants $m_0, M_0, K_0 > 0$ if
\begin{equation}\label{eq:good}
  m_0 \le v_i(\eta) \le M_0 \quad (0 \le i \le N), \qquad
  \|v(\eta) - \mathbf{1}\|_\infty \le K_0 a.
\end{equation}

\begin{lemma}[Entry into comparable heights]\label{lem:entry}
\leavevmode
\begin{enumerate}
\item In the small-noise regime $a \to 0$ of Theorem~\ref{thm:main}(1), for every $\delta > 0$ and fixed $B > 0$ there exist constants $m_0, M_0, K_0 > 0$ in~\eqref{eq:good} such that from every initial state and at every deterministic time $u_N \le t \le B\log N$, the configuration fails to be good with probability at most $\delta$.
\item At criticality $\alpha = 1/2$, for every fixed $t_{\max} > 0$ there exist constants $m_0, M_0, K_0 > 0$, a deterministic time $t_b \in (0, t_{\max})$, and $c_b > 0$ such that from every initial state the configuration is good at time $t_b$ with probability at least $c_b$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion we take $\mu(z(0)) = 1$. By~\eqref{eq:noise-small}, the mass $\mu(z(t))$ lies in $[1/2, 2]$ except with probability $o(1)$. The deterministic perpendicular component satisfies $\|(1-\Pi)P_t z(0)\|_\infty \le C e^{-g_* t} \le C a$ by Lemma~\ref{lem:heat}(2) since $t \ge u_N$. In turn, the random perpendicular component is $O(a)$ with arbitrarily high probability by~\eqref{eq:noise-small}. Dividing by $\mu(z(t))$ establishes~(1).

At criticality we first find a short interval on which the relative heights are bounded below. Let $t_0 = \min(t_{\max}/2, 1/2)$ and start with $\mu(z(0)) = 1$. At time $t_0$, the mass $X = \mu(z(t_0))$ has $\E X = 1$ by~\eqref{eq:sde-z} and bounded second moment by Lemma~\ref{lem:noise}(1), so $1 \le 1/2 + (\E X^2\,\Prob(X \ge 1/2))^{1/2}$, giving a uniform positive lower bound on $\Prob(X \ge 1/2)$. Restricting further to $\|z(t_0)\|_{C^\beta} \le A$ for a fixed large $A$ preserves a uniform positive probability by Lemma~\ref{lem:noise}(1). On this event some site satisfies $z_i(t_0) \ge 1/2$, and the $C^\beta$ modulus yields a scaled subinterval of fixed positive length $r_0 > 0$ on which $z_i(t_0) \ge h_* > 0$, uniformly even when the maximum lies at an endpoint.

To propagate the lower bound across $[0,1]$ we use the height order. We couple two height processes on the lattice $h_i\in\Z+i/2$ with the same multiplicative normalization, sharing up and down clocks at every site where their heights currently coincide, and using independent clocks where they differ. At a contact, any local maximum of the upper path is a local maximum of the lower path, and any local minimum of the lower path is a local minimum of the upper path, since all slopes are $\pm 1/2$ (using the single neighbor at endpoints). Hence no move at an equality site can invert the order, while at strictly separated sites the gap is at least $1$, so order persists forever and is preserved by the common time factor in~\eqref{eq:sde-z}.

Suppose $z \ge h$ on an interval. We construct a lower path by taking at site $i$ the largest height in $\Z + i/2$ whose raw exponential in the common units is at most $h\phi_i$. By~\eqref{eq:phi-ratio} the target heights at adjacent sites differ by at most $1/2$. After rounding down, adjacent differences are strictly between $-3/2$ and $3/2$. Since the two lattices alternate, the only possibilities are $\pm 1/2$. The relative heights lie in $[e^{-\lambda}h, h]$.

Outside the interval we let the lower path descend with slope $\pm 1/2$ away from the two ends. The slope constraint keeps this extension below the original path, and~\eqref{eq:phi-ratio} keeps its raw exponential below $h\phi_i$. We restart~\eqref{eq:sde-z} from the lower profile using the same relative time factor for both paths.

For one step of duration $\tau > 0$ we put $w = \sqrt{\tau}$ and require $8w < r_0$ and $(\lceil 2/w\rceil + 2)\tau < t_{\max} - t_0$. This is possible since the total time in the second condition is $O(\sqrt{\tau})$. Lemma~\ref{lem:heat}(4) gives a deterministic lower bound $\xi h$ with $\xi > 0$ independent of small $\tau$, since $e^{-\lambda} \ge 1/2$, on the interval enlarged by $w$ on each side. For sufficiently small $\tau > 0$, the noise in the comparison process has supremum at most $\xi h/2$ with probability at least $1/2$ by~\eqref{eq:noise-vanish}, uniformly over the interval chosen and the level $h$. The height order now gives the lower bound $\xi h/2$ for the original process on the enlarged interval with probability at least $1/2$.

Iterating $k_0 = \lceil 2/w\rceil + 2$ times, clipping at the domain ends and using $[0,1]$ once the domain is covered (mesh rounding loses at most $1/N$ per step), gives a fixed positive lower bound on the probability of success. On success there is a deterministic positive lower bound everywhere at time $t_b = t_0 + k_0 \tau < t_{\max}$. Applying Lemma~\ref{lem:noise}(1) at $t_b$ allows intersecting with a fixed upper bound at probability cost less than half the success probability. Dividing by $\mu(z(t_b))$ yields~\eqref{eq:good}, since $a \to 2\gamma > 0$.
\end{proof}

\section{Available valleys in a stationary path}\label{sec:valleys}

Where the two paths are separated, every upward move of the lower path reduces the gap. We will use the stationary chain as the lower path. This choice allows us to count such moves without a local equilibrium assumption on the other chain. An interior index $i \in \{1,\ldots,N-1\}$ is a \emph{valley} if $(\eta_i, \eta_{i+1}) = (0,1)$, allowing an upward move of $h_i$. Fix
\[
  m_N = \lceil N^{1/512}\rceil.
\]

\begin{lemma}[Stationary valley density]\label{lem:valleys}
Assume $b = O(N^{-1/2})$ and $L, R \in [\ell, 1-\ell]$. Under $\pi_N$, with probability $1 - o(1)$, every interval of height indices of cardinality at least $m_N$ contains at least $c$ times its cardinality in interior valleys.
\end{lemma}

\begin{proof}
The product bounds control counts of particles and holes, but an interval with plenty of both can still contain no pair $01$. We let the symmetric part of the dynamics act for a short time in disjoint boxes. The weak drift then costs little in any one box.

For the concentration estimates, note that for independent Bernoulli indicators with means at least $\zeta > 0$, the probability that their sum over $k$ trials falls below $\zeta k/2$ is at most $\exp(-((1 - e^{-1}) - 1/2)\zeta k)$, by applying Markov's inequality to $\exp(-\text{sum})$ and using $1 - y \le e^{-y}$. Set $J = \lceil(\log N)^2\rceil$, $u = J^4$ in physical time, and $D = \lceil J^6\rceil$. At the start of a stationary interval of physical length $u$, Lemma~\ref{lem:chain} (the Bernoulli sandwich) and the indicator bound over at most $2N$ tests ensure that, with probability $1 - o(1)$, every occupation interval of length $J$ contains at least $\ell J/2$ particles and at least $\ell J/2$ holes.

Conditional on any such initial configuration, we realize the interior dynamics by symmetric swaps at rate $q$ together with extra directed right arrows at rate $b$. For each interior pair $\{i, i+1\}$ whose box $[i-D, i+1+D]$ lies inside $\{1,\ldots,N\}$, run an isolated exclusion process on that box using the same interior clocks and no boundary reservoirs.

Simultaneously for all eligible pairs, the terminal occupations at $\{i, i+1\}$ agree with the full chain with probability $1 - o(1)$. Indeed, outside influence requires a time-ordered nearest-neighbor chain of at least $D$ rings reaching $\{i, i+1\}$ from the boundary of the box. There are at most $2^{D+1}$ choices for the first $D$ edges, and the expected number of time-ordered occurrences of each is at most $u^D/D!$ (by integrating over ordered times with each edge rate at most $1$, valid also for repeated edges via independent increments). Since $\log D! \ge D\log D - D$, the union bound $2N(2eu/D)^D$ vanishes.

In one isolated box the probability of any extra right arrow during $[0,u]$ is at most $b(2D+1)u = o(1)$. With only the swaps, the mean $m_x(r)$ satisfies the reflecting heat equation at rate $q$. The sites within distance $c J^2$ of $\{i,i+1\}$ contain at least $c'J$ disjoint intervals of length $J$, each with at least $\ell J/2$ particles and holes. The free-walk lower bound in Lemma~\ref{lem:heat} therefore bounds both $m_x(u)$ and $1 - m_x(u)$ below by some $\zeta > 0$ at $x \in \{i, i+1\}$.

To get a valley from these marginal bounds we use the sign of the covariance. At distinct sites $x < y$ the two-point function $\E[\eta_x \eta_y]$ solves the two-walker exclusion equation. The product $m_x m_y$ solves the same equation off adjacent sites. At adjacent sites, $\partial_r(m_x m_y)$ minus the two-walker generator applied to the product is $q(m_x - m_y)^2 \ge 0$. The initial configuration is fixed, so the two functions agree initially. Positivity of the semigroup gives $\E[\eta_i(u)\eta_{i+1}(u)] \le m_i(u) m_{i+1}(u)$. Hence the probability of $(\eta_i(u),\eta_{i+1}(u)) = (0,1)$ under the swaps is at least $(1 - m_i(u))m_{i+1}(u) \ge \zeta^2$. Restoring the extra arrows leaves a lower bound of $\zeta^2/2$ for large $N$.

In any height interval of length at least $m_N$, we discard at most $2D+4$ ineligible sites near its ends and partition the remainder into residue classes modulo $2D+3$. Within each residue class the isolated boxes are disjoint and conditionally independent given the initial configuration, and each class contains at least $c m_N/D$ sites. Applying the indicator bound and taking a union bound over at most $(N+1)^2(2D+3)$ interval-residue pairs yields $o(1)$ failure probability because $m_N/D \gg \log N$. The simultaneous agreement of the isolated boxes with the full chain transfers the estimate to the latter. Its law at time $u$ is stationary.
\end{proof}

\section{Coalescence of the heights and the mixing upper bound}\label{sec:upper}

We now have two paths with comparable relative heights. A small increase in the rates of inward moves will make them meet with positive probability. We estimate the cost of this change of law first, so that we can use the valley estimate for the original stationary chain. The error in the trial will depend only on the starting configuration of the lower path.

\begin{lemma}[Coupling trial]\label{lem:trial}
Fix constants $m_0, M_0, K_0 > 0$ in~\eqref{eq:good} and any maximum trial duration $h_{\max} \in (0, 1]$. There exist $h \in (0, h_{\max}]$, $p_* > 0$, and a nonnegative function $r_N$ on configurations with $\pi_N(r_N) = o(1)$, such that from any two good configurations $\eta, \xi$ the unmodified chains can be coupled to agree at scaled time $h$ with probability at least
\[
  p_* - r_N(\xi).
\]
\end{lemma}

\begin{proof}
\emph{Alignment and change of measure.} We take the second configuration as the lower path. Let $z^- = v(\xi)$ and lift $\eta$ in the same height lattice by the smallest integer vertical shift making $z^+ = c_+ v(\eta) \ge z^-$ everywhere (equivalently, first equate $h_0^+$ and $h_0^-$ and shift upward by the minimal nonnegative integer). Each integer shift multiplies $z^+$ by $e^\lambda$, so
\[
  1 \le \max_i \frac{v_i(\xi)}{v_i(\eta)} \le c_+
    \le e^\lambda \max_i \frac{v_i(\xi)}{v_i(\eta)} \le 1 + C a,
\]
using $\mu(v(\eta)) = \mu(v(\xi)) = 1$,~\eqref{eq:good}, boundedness of $a$, and $\lambda = a/\sqrt{N}$. Both aligned initial vectors lie in $[c, C]$ and within $C a$ of $\mathbf{1}$.

We write $\Prob$ for the ordered height coupling of Lemma~\ref{lem:entry}. Fix $U \ge 1$ before taking $N$ large. To define $\Qprob$, we increase the physical rate of each allowed downward move of the upper path and each allowed upward move of the lower path, \emph{only at sites of strict separation} ($h_i^+ > h_i^-$), by $U N^{-3/2}$. Under $\Prob$ every such jump already occurs as a single-path jump. The modified dynamics preserve $h^+ \ge h^-$, and once the two paths coincide everywhere they remain together.

We can bound the perturbed heights $(h^+, h^-)$ from above and below by unmodified copies starting at the respective initial heights. Index the clocks by site, height and direction. Each path listens only to the clocks at its current heights, so two paths use a common clock at a site precisely when they touch there. The ordinary rings preserve the order of all four paths. An extra ring moves an inner path only into the interval between the two inner heights. The two outer paths therefore retain their original marginal laws under $\Qprob$.

Over time $h \le 1$, the path Radon--Nikodym derivative $D = d\Qprob/d\Prob$ obeys
\begin{equation}\label{eq:lik-l2}
  \E_{\Prob}[D^2] \le \exp(C U^2) =: B_U.
\end{equation}
Indeed, in scaled time a jump of original rate $r$ increased by $d$ multiplies $D$ by $1 + d/r$ at the jump and adds $-d$ per unit time to $\log D$, so the conditional drift of $D^2$ divided by $D^2$ is $\sum (r((1 + d/r)^2 - 1) - 2d) = \sum d^2/r$. Every modified transition already has $r \ge c N^2$, $d = U\sqrt{N}$, and at most $2n$ transitions are modified at any state, so $\sum d^2/r \le C U^2$. Integration, justified by Poisson count domination, yields~\eqref{eq:lik-l2} and hence $\Qprob(E) \le \sqrt{B_U \Prob(E)}$.

\emph{Regular times.} The linear drift disappears when the difference is averaged against the reversible measure. We introduce the weighted area and the two exponents by setting
\[
  w = (z^+ - z^-)/a, \qquad A = \mu(w), \qquad
  \theta = \frac{\beta}{3 + \beta} = \frac{1}{193}, \qquad
  \sigma = \frac{3}{3 + \beta} = \frac{192}{193}.
\]
Under $\Qprob$, $A \ge 0$ has nonpositive drift because the linear evolution cancels identically under $\mu$ and every added inward jump decreases $A$. We choose $h \in (0, h_{\max}]$ small independently of $U$. We claim that at each deterministic $t \in [h/2, h]$, outside an event of $\Qprob$-probability at most $1/8$,
\begin{equation}\label{eq:regular}
  c_1 \le z_i^\pm(t) \le C_1, \qquad
  0 \le w_i(t) \le C_1, \qquad
  [w(t)]_\beta \le C_2(1 + U),
\end{equation}
where $c_1, C_1, C_2$ do not depend on $U$, although the threshold for $N$ may depend on $U$. The first two bounds follow from the outer paths. By Lemma~\ref{lem:heat}, their deterministic evolutions lie in $[c, C]$ and within $C a$ of $\mathbf{1}$. We choose $h \le h_{\max}$ small enough in~\eqref{eq:noise-vanish} to keep the amplitudes between positive constants except on an event of probability at most $1/32$ per path. By~\eqref{eq:noise-bdd} the noises are bounded by $C a$ with failure probability at most $1/64$ per path.

The $C^\beta$ seminorm requires an estimate on the inner paths themselves. In~\eqref{eq:sde-z} they have additional drifts $F^\pm$ satisfying $|F_i^\pm| \le C U a z_i^\pm$ in scaled time, since the added rate is $U\sqrt{N}$ and the jump size is $O(a z_i^\pm/\sqrt{N})$. The upper outer path bounds their pointwise $L^m$ norms, so the last assertion of Lemma~\ref{lem:noise} gives~\eqref{eq:noise-bdd} for their compensated convolutions. The deterministic difference divided by $a$ is bounded in $C^\beta$ at $t \ge h/2$ with a constant depending on $h$ by Lemma~\ref{lem:heat}. The extra drift convolution divided by $a$ has $L^m$ increments bounded by
\[
  C U \int_0^t \|K_{t-r}(i,\cdot) - K_{t-r}(j,\cdot)\|_2\,dr \le C U x_{ij}^{1/24}
\]
via~\eqref{eq:heat-diff} and Cauchy--Schwarz. Chaining (Lemma~\ref{lem:noise}) bounds $[w(t)]_\beta$ in $L^m$ by $C_h(1 + U)$. Taking $C_2$ large makes the third failure probability at most $1/32$.

Call $t \in [h/2, h]$ \emph{regular} if~\eqref{eq:regular} holds and the lower path satisfies the valley property of Lemma~\ref{lem:valleys}. For a fixed start $\xi$, define for the unmodified single chain
\[
  e_N(\xi) = \frac{2}{h}\int_{h/2}^h \Prob_\xi(\text{valley property fails at } t)\,dt.
\]
For the original law, stationarity and Lemma~\ref{lem:valleys} give $\pi_N(e_N) = o(1)$. By~\eqref{eq:lik-l2} and Cauchy--Schwarz in time, the $\Qprob$-expected fraction of $[h/2, h]$ that is irregular is at most $1/8 + \sqrt{B_U e_N(\xi)}$.

\emph{Weighted dissipation at regular times.} To measure how much of the area can be removed, let $S = \{i : w_i > 0\}$, and let $\cJ$ be the multiset of indices in $S$ supporting an allowed inward move (counted twice if both paths can move inward at $i$). Set
\[
  M(B) = \frac{1}{n}\sum_{i \in B} \phi_i^2, \qquad
  J_d = \frac{1}{n}\sum_{i \in \cJ} \phi_i^d \quad (d = 2, 4), \qquad
  R_* = C_3(1 + U),
\]
with $C_3$ chosen so that~\eqref{eq:regular} implies $\max(\|w\|_\infty, [w]_\beta) \le R_*$. Suppose $A > 0$ at a regular time. Lemma~\ref{lem:spectrum} gives three elementary geometric inequalities for any nonempty subset $B$ of size $k$ and any contiguous interval $I$ containing $B' \subset I$ with $|B'| \ge \delta |I|$, namely
\begin{equation}\label{eq:geom-phi}
  M(B) \ge c(k/n)^3, \qquad
  \frac{1}{n}\sum_{i \in B} \phi_i^4 \ge c M(B)^{5/3}, \qquad
  M(B') \ge c_\delta M(I).
\end{equation}
For $k \ge 8$ at least $k/2$ sites of $B$ are at distance at least $c k$ from both endpoints, and $\min\phi \ge c/\sqrt{N}$ handles $k < 8$. Cauchy--Schwarz and $k/n \le C M(B)^{1/3}$ give the second bound. For the third, if $P = \max_I \phi \ge 2C|I|/N$ then $\phi \ge P/2$ on $I$. Otherwise the first estimate applied to $B'$ gives a lower bound $c_\delta(|I|/n)^3$, which dominates $M(I)$ up to a constant.

On any interval of length less than $m_N$ $\max\phi$ and $\min\phi$ differ by a factor of at most $2$ for large $N$, since $m_N/N = o(N^{-1/2})$.

This last observation is useful on short intervals, where the valley estimate gives no information. We call a connected component of $S$ \emph{long} if its cardinality is at least $m_N$, and \emph{short} otherwise.
\begin{itemize}
\item If at least half of $A$ is supported on the union $B$ of long components,~\eqref{eq:geom-phi} and the valley property yield $J_2 \ge c M(B)$. On any component of size $k < n$, comparing to an adjacent zero gives $w \le R_*(k/N)^\beta$ (while if $S = \{0,\ldots,N\}$, $w \le R_*$). Using $k/n \le C M(B)^{1/3}$ and summing over components gives $A/2 \le C R_* M(B)^{1 + \beta/3}$, whence
\begin{equation}\label{eq:long-J2}
  J_2 \ge c(A/R_*)^\sigma.
\end{equation}
\item If more than half of $A$ is supported on the union $B$ of short components, then $A/2 \le R_*(m_N/N)^\beta M(B)$. Every short component contains an upper peak. At a left entrance from equality the upper slope is $+1/2$ and at a right exit it is $-1/2$, so any maximum of $h^+$ on the component admits a downward move (including at domain endpoints). By the factor-$2$ comparability of $\phi$ on short intervals and~\eqref{eq:geom-phi},
\begin{equation}\label{eq:short-J4}
  J_4 \ge \frac{c}{m_N} M(B)^{5/3}
      \ge \frac{c}{m_N}\left(\frac{A}{R_*}(N/m_N)^\beta\right)^{5/3}.
\end{equation}
\end{itemize}

At a regular time, each inward move at $i$ decreases $A$ by an amount comparable to $\phi_i^2 N^{-3/2}$ (combining~\eqref{eq:regular}, the weight $\phi_i^2/(na)$, and $|e^{\pm\lambda} - 1| \asymp a/\sqrt{N}$) and has unmodified scaled rate at least $c N^2$. Thus the drift of $A$ is at most $-c U J_2$, while the sum of unmodified rates times squared inward decrements is at least $c J_4$. To exploit the second bound when the available moves are sparse, we apply the time-dependent generator to the concave functional $f(A) = A^\theta$ ($f(0) = 0$). For $A > 0$, all linearization remainders are nonpositive, and an inward decrement $0 < y \le A$ contributes remainder at most $-\frac{1}{2}\theta\sigma A^{-1-\sigma} y^2$ (including $y = A$ by continuity). Hence at every regular time with $A > 0$, the negative drift of $f(A)$ is at least
\begin{equation}\label{eq:concave-drift}
  c\bigl(U J_2 A^{-\sigma} + J_4 A^{-1-\sigma}\bigr).
\end{equation}
In the long-component case~\eqref{eq:long-J2}, the first term is at least $c U R_*^{-\sigma} \ge c' U^\theta$. In the short-component case~\eqref{eq:short-J4}, the second term is at least
\[
  \frac{c\, N^{5\beta/3} A^{2/3 - \sigma}}{R_*^{5/3}\, m_N^{1 + 5\beta/3}}.
\]
Since $A \le C_1$, $2/3 - \sigma < 0$, and $5\beta/3 - (1 + 5\beta/3)/512 = 2363/98304 > 0$, this eventually exceeds $U^\theta$ for each fixed $U$.

At irregular times, concavity and nonpositive drift of $A$ still keep the drift of $f(A)$ nonpositive, and $A = 0$ is absorbing. Stopping after a fixed ring count (where positive $A$ is bounded away from zero for fixed $N$ and bounded time) and letting the count tend to infinity via nonnegativity of $f$ and the occupation integrals justifies integrating~\eqref{eq:concave-drift}.

\emph{Probability of coalescence.} We can now choose the strength of the inward drift. Since $A(0) = O(1)$, the $\Qprob$-expected time spent with $A > 0$ at regular times in $[h/2, h]$ is at most $C U^{-\theta}$. Fix $U \ge 1$ large enough that this expectation is at most $h/16$. Because $A(h) > 0$ implies $A > 0$ throughout $[h/2, h]$, combining with the irregular-time bound yields
\[
  \Qprob(A(h) > 0) \le \frac{1}{4} + \sqrt{B_U e_N(\xi)}.
\]
Whenever $e_N(\xi) \le 1/(16 B_U)$, we obtain $\Qprob(A(h) = 0) \ge 1/2$, and hence $\Prob(A(h) = 0) \ge 1/(4 B_U)$ by~\eqref{eq:lik-l2}. Setting $p_* = 1/(4 B_U)$ and $r_N(\xi) = p_*\,\1_{\{e_N(\xi) > 1/(16 B_U)\}}$ gives $\pi_N(r_N) = o(1)$, and $A(h) = 0$ implies exact height (hence occupation) coalescence.
\end{proof}

\begin{proposition}[Mixing upper bounds]\label{prop:upper}
In Theorem~\ref{thm:main}(1), for every fixed $\varepsilon > 0$ there exists $C_\varepsilon > 0$ such that $d_N(N^2(u_N + C_\varepsilon)) \le \varepsilon$ eventually. In Theorem~\ref{thm:main}(2), $d_N(N^2 C_\varepsilon) \le \varepsilon$ eventually.
\end{proposition}

\begin{proof}
We couple an arbitrary start $\eta$ to a stationary start $\xi \sim \pi_N$. Once a pair agrees at the end of a trial, it runs with common clocks thereafter. In the small-noise regime we wait until $u_N$ and then apply Lemma~\ref{lem:trial} with $h_{\max} = 1$ for a fixed number of trials of length $h$. If entry fails we use any coupling with the correct marginals.

At each deterministic trial start, the probability that either marginal fails to be good is at most $2\delta$ by Lemma~\ref{lem:entry}(1), with $B > \limsup u_N/\log N$. This bound is unconditional and includes paths already matched. Write $F_j$ for the probability of being unmatched after $j$ trials and $E_j$ for the corresponding event. The estimate $\E[\1_{E_j} r_N(\xi_j)] \le \E[r_N(\xi_j)] = \pi_N(r_N)$ does not require the law of $\xi_j$ conditional on $E_j$ to be stationary. Thus
\[
  F_{j+1} \le (1 - p_*) F_j + 2 p_* \delta + \pi_N(r_N).
\]
Choosing $\delta < \varepsilon/8$, then $j$ fixed with $(1 - p_*)^j < \varepsilon/4$, and finally $N$ large yields $F_j \le \varepsilon$.

At criticality $\alpha = 1/2$, we precede each trial by an independent run of length $t_b$ for unmatched pairs via Lemma~\ref{lem:entry}(2) (with $t_{\max} = 1$). Conditionally on any unmatched starting pair, both marginals become good with probability at least $c_b^2$ by independence, while matched pairs continue together and the unconditional second marginal remains $\pi_N$. Thus
\[
  F_{j+1} \le (1 - p_* c_b^2) F_j + \pi_N(r_N),
\]
and the mismatch probability bounds total variation. The second assertion follows by fixing $j$ large before taking $N$ large.
\end{proof}

\section{An endpoint determinant and the mixing lower bounds}\label{sec:lower}

For the lower bounds we want to compare shapes without dividing by the random mass of either path. An antisymmetric product does this, provided the two evolutions have no simultaneous jumps at distinct height indices. We therefore return to the \emph{basic occupation coupling} of Lemma~\ref{lem:chain}, with shared bond arrows and boundary clocks. We denote the full and empty initial configurations by $+$ and $-$, normalizing their initial exponential vectors separately to $\mu(z^\pm(0)) = 1$. Define
\[
  D(t) = \sum_{i=1}^N\bigl(\eta_i^+(t) - \eta_i^-(t)\bigr), \qquad
  W(t) = z_N^+(t) z_0^-(t) - z_0^+(t) z_N^-(t).
\]

\begin{lemma}[Antisymmetric two-coordinate identity]\label{lem:wedge}
For any two initial configurations under the basic occupation coupling,
\begin{equation}\label{eq:wedge-id}
  \E\bigl[z_i^+(t) z_j^-(t) - z_i^-(t) z_j^+(t)\bigr]
  = (P_t z^+(0))_i (P_t z^-(0))_j - (P_t z^-(0))_i (P_t z^+(0))_j.
\end{equation}
For full and empty starts, $W(t) \ge 0$ pathwise and there exists a fixed $T_0 \ge 1$ such that
\begin{equation}\label{eq:wedge-exp}
  c e^{-g_* t} \le \E[W(t)] \le C e^{-g_* t} \qquad (t \ge T_0).
\end{equation}
\end{lemma}

\begin{proof}
At distinct indices $i \ne j$, the two height coordinates never jump simultaneously, even under shared occupation arrows. Hence the conditional drift of the product $z_i^+(t)z_j^-(t)$ is simply the sum of the two marginal drifts acting on coordinates $i$ and $j$. On the diagonal $i = j$, both the antisymmetric array and the result of applying $G \otimes I + I \otimes G$ to it vanish identically. Thus the expected antisymmetric matrix solves the linear ODE with commuting generator $G \otimes I + I \otimes G$, proving~\eqref{eq:wedge-id}. By coordinatewise order and the height slope convention,
\begin{equation}\label{eq:wedge-path}
  W(t) = z_0^+(t) z_N^-(t)\bigl(e^{\lambda D(t)} - 1\bigr)
       = z_N^+(t) z_0^-(t)\bigl(1 - e^{-\lambda D(t)}\bigr) \ge 0.
\end{equation}

Put $c_\pm = \mu(U_1 z^\pm(0))$. By Lemma~\ref{lem:heat}(2), $P_t z^\pm(0) = \mathbf{1} + e^{-g_* t} c_\pm U_1 + O_\infty(e^{-g_2 t})$, where $O_\infty$ denotes an $\ell^\infty$ error bound, and all four endpoints stay bounded for $t \ge 1$. Substituting into~\eqref{eq:wedge-id} at $(i,j) = (N,0)$, the pure $U_1 \otimes U_1$ terms cancel, leaving leading coefficient
\[
  (c_+ - c_-)\bigl(U_1(N) - U_1(0)\bigr)
\]
multiplying $e^{-g_* t}$, with remainder $O(e^{-g_2 t})$. Lemma~\ref{lem:spectrum} bounds $U_1(N) - U_1(0) = \psi_N/\phi_N - \psi_0/\phi_0$ away from zero on the negative side. It remains to check that $c_+ - c_-$ has the same property. This is the difference of the means of $f_i = \psi_i/\phi_i$ under weights proportional to $\phi_i e^{\lambda i/2}$ and $\phi_i e^{-\lambda i/2}$, respectively.

For $\alpha < 1$ we have $\lambda N \to \infty$, so the two measures concentrate at opposite endpoints, the first on the right and the second on the left. Indeed, Lemma~\ref{lem:spectrum} bounds the mass of $\phi$ in any fixed end interval from below. Comparison with the interval of half the width bounds the tail beyond distance $\delta N$ by $C_\delta e^{-\lambda\delta N/4}$. Uniform Lipschitz continuity now gives $c_+ - c_- \le -c$.

When $\alpha = 1$, the two discrete weights converge to continuum measures on $[0,1]$ proportional to $\phi(x)e^{\pm\gamma x}$, where $\phi, \psi$ are the normalized continuum eigenfunctions with finite Robin conditions at both ends. We verify that $f = \psi/\phi$ is strictly decreasing. For the discrete second eigenvector $\psi$, orthogonality to $\phi > 0$ forces at least one sign change. Consecutive zeros are impossible by the recurrence, and any interior zero has neighbors of opposite sign. Write $\psi^{(j)}$ for the restrictions to the maximal intervals of constant nonzero sign, extended by zero. For $v=\sum_j a_j\psi^{(j)}$, put $\rho_i=a_j$ on the corresponding interval and $\rho_i=0$ at zeros of $\psi$. Subtracting $\langle \rho^2\psi,(H-E_1 I)\psi\rangle=0$ from the quadratic form gives
\[
  \langle v,(H-E_1 I)v\rangle
  =-\frac{N^2s}{n}\sum_{i=0}^{N-1}\psi_i\psi_{i+1}(\rho_i-\rho_{i+1})^2\ge0.
\]
Only edges joining opposite signs can contribute. Three sign intervals would therefore give a three-dimensional nonnegative subspace for $H-E_1 I$, contrary to $E_2<E_1$.

Uniform convergence implies that the continuum eigenfunction $\psi$ changes sign at most once, and the opposite endpoint signs force exactly one simple interior zero. From $(\phi^2 f')' = -2g\phi\psi$ with $f'(0) = f'(1) = 0$, the integral $\int_0^x \phi\psi$ is strictly positive on $(0,1)$, so $f' < 0$ on $(0,1)$. Let $\nu$ denote the measure with negative tilt. Twice the $\nu$-covariance of $f$ with $e^{2\gamma x}$ is $\iint(f(x) - f(y))(e^{2\gamma x} - e^{2\gamma y})\,d\nu(x)\,d\nu(y) < 0$, proving $c_+ - c_- \le -c$ via Riemann summation. Since $g_2 - g_* \ge c$, this yields~\eqref{eq:wedge-exp}.
\end{proof}

\begin{proposition}[Small-noise lower bounds and optimal window]\label{prop:small-lower}
Under Theorem~\ref{thm:main}(1) ($a \to 0$),
\[
  \lim_{v \to \infty}\liminf_{N \to \infty} d_N\bigl(N^2(u_N - v)\bigr) = 1, \qquad
  \liminf_{N \to \infty} d_N\bigl(N^2(u_N + v)\bigr) > 0 \quad (v \in \R).
\]
In particular, $t_N(\varepsilon) = N^2 u_N + O_\varepsilon(N^2)$ with cutoff window of optimal order $N^2$.
\end{proposition}

\begin{proof}
The determinant is the numerator that appears when we subtract two endpoint ratios. We use the bounded $[0,1]$-valued observable
\[
  F(\eta) = \frac{z_N}{z_N + z_0}
          = \frac{(\phi_0/\phi_N)\exp\bigl(\lambda(\sum_{i=1}^N \eta_i - N/2)\bigr)}{1 + (\phi_0/\phi_N)\exp\bigl(\lambda(\sum_{i=1}^N \eta_i - N/2)\bigr)},
\]
writing $F(y) = y_N/(y_N + y_0)$ for any positive vector $y$. With $\mu(z(0)) = 1$, set $y = P_t z(0)$ and $X = \mu(z(t))$. At $t = u_N + v$ for any fixed $v \in \R$, Lemma~\ref{lem:heat}(2) gives $y = \mathbf{1} + O_\infty(e^{-g_* t})$, and the cancellation $z - X y = (1 - \Pi)I - (X - 1)(y - \mathbf{1})$ together with~\eqref{eq:noise-small} gives
\begin{equation}\label{eq:z-minus-Xy}
  \bigl\|\|z(t) - X y\|_\infty\bigr\|_{L^m}
  \le C_m a + C_m a\sqrt{1+t}\,e^{-g_* t} \le C'_m a,
\end{equation}
where $C'_m$ is independent of the fixed shift $v$ once $N$ is sufficiently large for that shift. Outside an event of probability $O_m((a\sqrt{1+t})^m)$, we have $X \in [1/2, 2]$. On this mass interval, $F(z(t)) - F(y) = F(z(t)) - F(X y)$ is bounded by $C\|z(t) - X y\|_\infty$ (by direct subtraction when $\|z(t) - X y\|_\infty$ is small, and by boundedness of $F$ otherwise). Because $m \ge 128$ and $a$ decays polynomially,
\begin{equation}\label{eq:F-L2}
  \E\bigl|F(\eta(t)) - F(y)\bigr|^2 \le C a^2.
\end{equation}

For the extreme deterministic profiles $y^\pm = P_t z^\pm(0)$, Lemma~\ref{lem:wedge} and the bounded endpoint sums give $F(y^+) - F(y^-) \ge c e^{-g_* t}$ for $t \ge T_0$. Starting in stationarity, we apply~\eqref{eq:F-L2} conditionally on $\eta(0)$ at time $u_N$. Since every $y$ then lies within $C a$ of $\mathbf{1}$, we obtain $\E_{\pi_N}|F - F(\mathbf{1})|^2 \le C a^2$.

At $t = u_N - v$ at least one extreme center has distance at least $c a e^{g_* v}$ from $F(\mathbf{1})$. We test the interval about this center of radius one third of that distance. The two second-moment bounds give $d_N(N^2(u_N - v)) \ge 1 - C e^{-2 g_* v}$ for fixed $v > 0$ and large $N$, proving the first assertion.

To detect a signal even to the right of the window we use the sign of the determinant. At $t = u_N + v$,~\eqref{eq:noise-small},~\eqref{eq:z-minus-Xy}, and the deterministic bounds place all four endpoints $z_0^\pm(t), z_N^\pm(t)$ inside a fixed $[c, C]$ outside an event of probability $O_m((a\sqrt{1+t})^m)$. Because~\eqref{eq:noise-small} and the deterministic estimate give uniformly bounded fourth moments here, Cauchy--Schwarz makes the exceptional contribution to $\E W(t)$ at most $o(a)$. On the complement,
\[
  F(\eta^+(t)) - F(\eta^-(t))
  = \frac{W(t)}{(z_N^+(t) + z_0^+(t))(z_N^-(t) + z_0^-(t))} \ge c W(t),
\]
and the difference is nonnegative everywhere. Thus $\E[F(\eta^+(t)) - F(\eta^-(t))] \ge c a e^{-g_* v} - o(a)$, while both centered variances around $F(\mathbf{1})$ are $O_v(a^2)$ by~\eqref{eq:F-L2}.

Under a maximal coupling matching the common mass of the two laws, Cauchy--Schwarz on the mismatch event bounds the squared difference of expectations by twice the sum of the two centered second moments times their total-variation distance. Hence the total-variation distance between the two extreme laws has positive $\liminf$, and $d_N$ is at least half as large, proving the second claim.

Combining with Proposition~\ref{prop:upper} gives $t_N(\varepsilon) = N^2 u_N + O_\varepsilon(N^2)$ and cutoff since $u_N \to \infty$. To see optimality, we choose a fixed $C$ with $t_N(1/2) \le N^2(u_N + C)$ eventually, and pick a fixed $\varepsilon \in (0, 1/2)$ strictly below $\liminf_N d_N(N^2(u_N + C + 1))$. Then $t_N(\varepsilon) - t_N(1/2) \ge N^2$ eventually, excluding any window $o(N^2)$ around any center.
\end{proof}

\begin{proposition}[Critical lower bounds and absence of cutoff]\label{prop:crit-lower}
At criticality $\alpha = 1/2$,
\[
  \lim_{t \downarrow 0}\liminf_{N \to \infty} d_N(t N^2) = 1, \qquad
  \liminf_{N \to \infty} d_N(T N^2) > 0 \quad (0 < T < \infty).
\]
Consequently, $t_N(\varepsilon) = \Theta_\varepsilon(N^2)$ for every fixed $0 < \varepsilon < 1$, and there is no cutoff along any subsequence.
\end{proposition}

\begin{proof}
The determinant gives a lower bound at each fixed positive time, even though the endpoint values now fluctuate on the scale of their means. For $T \ge T_0$ let $B = (z_N^+ + z_0^+)(z_N^- + z_0^-)$ and $\Delta F = F(\eta^+) - F(\eta^-) \in [0, 1]$, so $W = B\,\Delta F$. By~\eqref{eq:wedge-exp}, Cauchy--Schwarz, and Lemma~\ref{lem:noise}(1),
\[
  c^2 e^{-2 g_* T} \le (\E W)^2 \le \E[B^2]\,\E[\Delta F] \le C e^{CT}\,\E[\Delta F].
\]
Since the mean difference of a $[0,1]$-valued observable is bounded by twice $d_N$, we obtain $d_N(T N^2) \ge c' e^{-C' T}$, and monotonicity extends a positive lower bound to all $0 < T < T_0$.

For the short-time limit we need distances arbitrarily close to one. The preceding two-state comparison only gives a positive lower bound. We instead construct a finite family of profiles with disjoint ranges of likely endpoint ratios.

Fix an integer $J \ge 2$. Let $f$ vanish on $[0, 1/4]$, equal $1$ on $[3/4, 1]$ and interpolate linearly on $[1/4, 3/4]$. For $k = 1, \ldots, J$ we round $(\log\phi_i + k f(i/N))/\lambda$ down to $\Z + i/2$ at each $i$. On the constant pieces the unrounded slope has magnitude at most $1/2$ by~\eqref{eq:phi-ratio}. On and near the middle interval the bound is $O_J(1/(N\lambda)) = o(1)$ by Lemma~\ref{lem:spectrum}. Thus the rounding gives a legal height path whose relative profile $z^{(k)}(0)$ converges uniformly to $e^{k f}$, the rounding factor lying in $[e^{-\lambda}, 1]$.

By Lemma~\ref{lem:heat}(4) applied to the Lipschitz function $e^{k f}$, the deterministic evolution changes $z^{(k)}$ by at most $C_J\sqrt{t} + o(1)$ in $\ell^\infty$. By~\eqref{eq:noise-vanish}, as $N \to \infty$ and then $t \downarrow 0$, the observable $F$ lies with probability $1 - o(1)$ in any fixed neighborhood of $e^k/(1 + e^k)$. Of $J$ disjoint neighborhoods, at least one has stationary mass at most $1/J$. The worst initial state can depend on the system size, so $\lim_{t\downarrow 0}\liminf_N d_N(t N^2) \ge 1 - 1/J$. Letting $J \to \infty$ proves the first assertion.

Combined with Proposition~\ref{prop:upper}, this yields $t_N(\varepsilon) = \Theta_\varepsilon(N^2)$ for every fixed $0 < \varepsilon < 1$. Given an eventual bound $t_N(1/2) \le C N^2$, a fixed $\varepsilon \in (0, 1/2)$ strictly smaller than $\liminf_N d_N(2 C N^2)$ gives $t_N(\varepsilon)/t_N(1/2) \ge 2$ eventually, ruling out cutoff along every subsequence. The same two levels work for the whole sequence.
\end{proof}

Even at arbitrarily short fixed times, one coupling trial suffices for the strict upper bound $\limsup_N d_N(S N^2) < 1$ for every fixed $S > 0$, completing Theorem~\ref{thm:main}(2).

\begin{corollary}[Strict finite-time total-variation bounds at criticality]\label{cor:strict-finite}
Under Theorem~\ref{thm:main}(2) ($\alpha = 1/2$), for every fixed $0 < S < \infty$,
\[
  0 < \liminf_{N \to \infty} d_N(S N^2) \le \limsup_{N \to \infty} d_N(S N^2) < 1.
\]
\end{corollary}

\begin{proof}
Proposition~\ref{prop:crit-lower} gives the lower bound. Fix $S > 0$. We apply Lemma~\ref{lem:entry}(2) with $t_{\max} = S/2$, taking $t_0 = \min(S/4, 1/2)$ and a propagation step $\tau > 0$ so small that $(\lceil 2/\sqrt{\tau}\rceil + 2)\tau < S/4$. This gives constants in~\eqref{eq:good}, a deterministic time $t_b < S/2$ and $c_S > 0$ such that every start is good at time $t_b$ with probability at least $c_S$.

With these constants and $h_{\max} = \min(1,S/2)$, Lemma~\ref{lem:trial} gives a duration $h \le S/2$, a success parameter $p_{*,S} > 0$ and an error $r_N$ with $\pi_N(r_N) = o(1)$. We run the chains from $\eta$ and $\xi \sim \pi_N$ independently until $t_b$. Both are then good with probability at least $c_S^2$. One trial of length $h$ and monotonicity over the remaining time $S - (t_b + h) \ge 0$ give
\[
  d_N(S N^2) \le d_N\bigl((t_b + h)N^2\bigr) \le 1 - p_{*,S} c_S^2 + \pi_N(r_N).
\]
Since $\pi_N(r_N) \to 0$, taking $\limsup_{N\to\infty}$ yields $\limsup_N d_N(S N^2) \le 1 - p_{*,S} c_S^2 < 1$.
\end{proof}

Together with the spectral limit in Lemma~\ref{lem:spectrum} and the window estimate in Proposition~\ref{prop:small-lower}, this proves Theorem~\ref{thm:main}.

\section{Limits of discrepancy and linear-mode estimates}\label{sec:obstructions}

The occupation coupling used for the lower bound minimizes the expected Hamming distance between the two extreme laws. Why does it fail to give the right upper bound? We compute the time at which this expectation becomes small, then examine the additional cost of requiring a local drift inequality. A separate spectral calculation shows what happens to the deterministic height modes below criticality. These estimates concern the methods themselves. They give no mixing lower bound on their own.

\subsection{Optimal first moment of occupation distance}\label{subsec:obs-first}

The first question allows any joint law at the observation time. Let $H_0(\eta, \xi) = \sum_{i=1}^N |\eta_i - \xi_i|$ denote Hamming distance. At physical time $u \ge 0$, define
\[
  \cD_N(u) = \max_{\eta, \xi} \min_{\text{couplings of }\cP_u(\eta,\cdot),\,\cP_u(\xi,\cdot)} \E[H_0], \qquad
  T_D(\delta) = \inf\{u \ge 0 : \cD_N(u) \le \delta\},
\]
where the inner minimum ranges over all couplings of the two time-$u$ laws (not necessarily Markovian). Any argument based solely on $\Prob(\text{mismatch}) \le \E H_0$ across all starting pairs must wait at least until $T_D(\delta)$. This remains true for deterministic positive site weights normalized by the smallest weight. Such a distance dominates $H_0$, with equality for uniform weights.

\begin{theorem}[Logarithmic loss of the optimal occupation first moment]\label{thm:obs-first-moment}
At every physical time $u \ge 0$, $\cD_N(u)$ equals the expected number of discrepancies between full and empty starts under the basic occupation coupling, and is nonincreasing in $u$. Under the hypotheses of Theorem~\ref{thm:main}:
\begin{enumerate}
\item When $1/2 < \alpha \le 1$, set $v_N = g_*^{-1}\log(1/\lambda)$ and
\[
  C_N = \bigl(\mu(U_1 z^+(0)) - \mu(U_1 z^-(0))\bigr)\bigl(U_1(N) - U_1(0)\bigr),
\]
with mass-one full and empty vectors as in Lemma~\ref{lem:wedge}. Then $c \le C_N \le C$ eventually, and uniformly for $s'$ in any fixed bounded interval,
\[
  \cD_N\bigl(N^2(v_N + s')\bigr) = C_N e^{-g_* s'} + o(1).
\]
Hence for every fixed $\delta > 0$ and $0 < \varepsilon < 1$,
\[
  T_D(\delta) = \frac{N^2}{g_*}\log\frac{C_N}{\delta\lambda} + o(N^2), \qquad
  T_D(\delta) - t_N(\varepsilon) = \frac{N^2\log N}{2 g_*} + O_{\delta,\varepsilon}(N^2),
\]
and in particular $T_D(\delta)/t_N(\varepsilon) \to \alpha/(\alpha - 1/2)$.
\item When $\alpha = 1/2$, we have $T_D(\delta) = \Theta_\delta(N^2\log N)$ for every fixed $\delta > 0$, even though $t_N(\varepsilon) = \Theta_\varepsilon(N^2)$. More precisely, for all $t \ge T_0$ and sufficiently large $N$,
\[
  c\sqrt{N}\,e^{-Ct} \le \cD_N(N^2 t) \le C N e^{-c t}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Under the basic coupling, every trajectory stays sandwiched between the full and empty trajectories, for which the difference of expected particle counts equals $\E[H_0]$. For any coupling of the two extreme time-$u$ laws, that same difference is a lower bound on $\E[H_0]$ by the triangle inequality, proving optimality. Bulk jumps preserve total particle number and boundary moves can only remove discrepancies between full and empty, establishing monotonicity.

Let $D(t)$ and $W(t)$ be as in Lemma~\ref{lem:wedge} in scaled time. In the first case write $r = \alpha - 1/2 > 0$. By~\eqref{eq:noise-small} and Lemma~\ref{lem:heat}(2), at $t = v_N + s'$, where $e^{-g_* v_N} = \lambda$, each of the four endpoint variables satisfies $\|z_i^\pm(t) - 1\|_{L^m} \le C_m(N^{-r}\sqrt{\log N} + N^{-\alpha})$ for any fixed even $m \ge 128$ and bounded $s'$. We take $m > 16/r$. The probability that some endpoint differs from $1$ by more than $N^{-r/2}$ is then $O(N^{-6})$, so the exceptional set contributes $O(N^{-5})$ to $\E[D]$ and, by the fourth-moment bound, $O(N^{-3})$ to $\E[W]$.

On the complement we use both forms of~\eqref{eq:wedge-path}. Bounding the exponential difference from below in the first and from above in the second gives $(1 - C N^{-r/2})\lambda D \le W \le (1 + C N^{-r/2})\lambda D$. Lemma~\ref{lem:wedge} gives $\E[W(t)] = C_N e^{-g_* t} + O(e^{-g_2 t})$ with $c \le C_N \le C$. Since $g_2 - g_* \ge c$ and $v_N \to \infty$, division by $\lambda$ proves the stated asymptotic for $\cD_N$. Evaluating at $s' = g_*^{-1}\log(C_N/\delta) \pm h$ with any fixed $h > 0$ brackets $T_D(\delta)$ by monotonicity. The gap and the ratio follow from Theorem~\ref{thm:main}(1) and $\log(a/\lambda) = \frac{1}{2}\log N$.

At criticality we need a bound that remains valid for growing times. The observable $F$ of Proposition~\ref{prop:small-lower} is a logistic function of $\lambda\sum \eta_i + \text{const}$, whose derivative is at most $1/4$ (since $(1+x)^2 \ge 4x$). Thus $\frac{1}{4}\lambda\E[D(t)] \ge \E[\Delta F] \ge c e^{-C t}$ for all $t \ge T_0$ by the proof of Proposition~\ref{prop:crit-lower} (valid for growing $t$ via Lemma~\ref{lem:noise}(1)), giving $\cD_N(N^2 t) \ge c'\sqrt{N} e^{-C t}$.

Conversely, Proposition~\ref{prop:upper} gives a fixed scaled block length $B$ at which the maximum pairwise total-variation distance is at most $1/2$. Iterating maximal couplings across blocks yields pairwise total-variation distance at most $2^{-\lfloor t/B\rfloor}$, and multiplying by $N$ gives $\cD_N(N^2 t) \le C N e^{-ct}$. Choosing $t = (\log N)/(4C)$ and $t = 2(\log N)/c$ yields $T_D(\delta) = \Theta_\delta(N^2\log N)$.
\end{proof}

\begin{remark}
For a certificate measured directly against $\pi_N$ rather than worst-pair extremes, the optimal worst-start expected Hamming distance lies between $\cD_N/2$ and $\cD_N$ (by the sandwich and the triangle inequality on expected particle counts), so the leading logarithmic gap and the critical $\Theta(N^2\log N)$ threshold persist unchanged.
\end{remark}

\subsection{Uniform bounds using local additive costs}\label{subsec:obs-local}

A single discrepancy sees both neighboring occupations. We ask how fast a site cost can decay if the same inequality must work for every choice of these neighbors. We use physical time throughout $0 < \alpha \le 1$ with arbitrary fixed $L, R \in (0,1)$, assuming $N \ge 2$. Write $k_L = pL + q(1-L)$, $k_R = qR + p(1-R)$, and $r = p/q$. For $w \in \R^N$, define the nonlinear drift map
\[
  \cF_i(w) = \sum_{\substack{1 \le j \le N \\ |i-j|=1}} \max_{c \in \{q,p\}} c(w_j - w_i)
             - (\1_{i=1} k_L + \1_{i=N} k_R) w_i.
\]
A uniform local additive-cost certificate assigns site $i$ a cost $w_i(t)$ for a single discrepancy with remaining time $t$, starting from $w_i(0) \ge 1$ and obeying the differential inequality
\begin{equation}\label{eq:local-cost}
  w_i'(t) \ge \cF_i(w(t))
\end{equation}
for continuous, piecewise $C^1$ trajectories $w(t)$, certifying worst-pair expected cost $\sum_{i=1}^N w_i(t)$.

\begin{theorem}[Exponential obstruction for uniform local additive costs]\label{thm:obs-local}
Inequality~\eqref{eq:local-cost} is necessary and sufficient for the uniform infinitesimal drift bound on additive discrepancy costs across all ordered configuration pairs under the basic coupling. Its unique minimal solution $w^*(t)$ satisfies $w^*(0) = \mathbf{1}$ and $(w^*)' = \cF(w^*)$. Setting $T_{\mathrm{loc}}(\delta) = \inf\{t \ge 0 : \sum_{i=1}^N w_i^*(t) \le \delta\}$, for every fixed $\delta > 0$,
\[
  T_{\mathrm{loc}}(\delta) \sim \frac{\log N}{\kappa_N}, \qquad
  \kappa_N = \sup_{w > 0} \min_{1 \le i \le N} \frac{-\cF_i(w)}{w_i},
\]
where $\kappa_N$ is attained and equals the minimum principal killing eigenvalue among all path generators formed by independently choosing $q$ or $p$ on each oriented neighbor transition, with endpoint killing rates $k_L, k_R$. Moreover,
\[
  \kappa_N \sim 2 b^2 r^{-N/2} \quad (0 < \alpha < 1), \qquad
  \kappa_N \asymp N^{-2} \quad (\alpha = 1).
\]
\end{theorem}

\begin{proof}
\emph{Drift of one discrepancy.} A discrepancy moves right at rate $p$ into a common hole and at rate $q$ into a common particle (and left at rates $q$ and $p$, respectively), while a boundary discrepancy vanishes at rate $k_L$ or $k_R$. For a lone discrepancy, the two neighboring background occupations can be chosen independently to attain every row maximum in $\cF_i(w)$. For multiple discrepancies, an edge joining two discrepancies contributes zero, while the sum of the two formal maxima for that edge is $(p - q)|w_i - w_j| \ge 0$, preserving sufficiency.

Applying the time-dependent drift inequality to $\sum_i w_i(t-u)(\eta_i^+(u) - \eta_i^-(u))$ proves sufficiency, while single-discrepancy backgrounds force necessity (no Markov coupling can improve the instantaneous bound at a lone discrepancy because expected signed differences are fixed by the marginals).

Since $\cF$ is globally Lipschitz in $\ell^\infty$ and quasimonotone (increasing in every coordinate $j \ne i$), Picard iteration yields existence and uniqueness of $w^*$. Comparison with a supersolution increased by $\epsilon e^{At}\mathbf{1}$ ($A$ exceeding the Lipschitz constant) rules out a first contact from below and gives minimality. Comparing with the constant sub- and supersolutions gives $0 \le w^*(t) \le \mathbf{1}$. Comparison with a time translate now gives monotonicity in $t$.

\emph{The optimal exponent.} For each fixed choice of oriented neighbor rates, the resulting killed matrix $B$ is symmetric in the inner product weighted by $\omega_1 = 1$, $\omega_{i+1}/\omega_i = B_{i,i+1}/B_{i+1,i}$, and its negative has positive definite quadratic form. The energy is the sum of the weighted squared gradients and the two killing terms. The smallest eigenvalue $\kappa(B) > 0$ of $-B$ has strictly positive left and right eigenvectors. If $\cF(w) \le -\kappa w$ for $w > 0$, multiplying $Bw \le -\kappa w$ by the positive left eigenvector yields $\kappa \le \kappa(B)$.

Conversely, let $B$ minimize $\kappa(B)$ with positive right eigenvector $v$. If any coordinate satisfied $\cF_i(v) > (Bv)_i$, choosing maximizing rows would yield $B' v \ge -\kappa(B)v$ with at least one strict inequality. Multiplication by the new positive left eigenvector gives $\kappa(B') < \kappa(B)$, a contradiction. Hence $\cF(v) = -\kappa(B)v$ and $\kappa_N = \min_B \kappa(B)$.

\emph{Resistance to the endpoints.} Since both killing rates lie between the bulk jump rates, it suffices to compare the two symmetric killing problems $k_L = k_R = k$ for $k \in \{q, p\}$, which sandwich both $w^*$ and $\kappa_N$. For symmetric killing $k$, let $B^{(k)}$ denote the inward-drift matrix with rate $p$ toward the middle, $q$ away from the middle, and $q$ in both directions across any central tie. Put $m = \lfloor N/2\rfloor$, $j_* = \lceil N/2\rceil$, and
\[
  \omega_i = r^{\min(i-1, N-i)}, \qquad M = \sum_{i=1}^N \omega_i, \qquad
  R_i = \frac{1}{k} + \frac{1}{p}\sum_{a'=0}^{i-2} r^{-a'} \quad (1 \le i \le j_*), \qquad
  R = R_{j_*}.
\]
We normalize the positive right eigenvector $v$ of $-B^{(k)}$ for $\kappa_k = \kappa(B^{(k)})$ to $v_{j_*} = 1$. By simplicity and reflection, $v$ is symmetric. Summing the eigen-equation from the left gives
\[
  \omega_i p(v_{i+1} - v_i) = k v_1 - \kappa_k\sum_{j \le i} \omega_j v_j \quad (i < j_*), \qquad
  k v_1 = \frac{\kappa_k}{2}\sum_{j=1}^N \omega_j v_j,
\]
so $v$ increases towards the middle. Each neighbor rate therefore realizes the appropriate maximum, and $\cF(v) = -\kappa_k v$, proving that $\kappa_k$ is optimal for symmetric killing. The current on the left decreases as we approach the middle. Equivalently, the eigenvector is concave in $R_i$ after adjoining the value zero at resistance zero. Thus $v_i \ge R_i/R$ on the left.

The same choice of rates works for the evolution from constant initial data. Indeed, $f(t) = e^{t B^{(k)}}\mathbf{1}$ stays symmetric, nonnegative and increasing towards the middle. For $N=2$ this follows from symmetry. For $N\ge3$ the differences $d_i = f_{i+1} - f_i$ with $i < j_*$ satisfy a linear system with nonnegative off-diagonal entries, zero initial data and nonnegative forcing $k f_1$ in coordinate~$1$. Hence $d_i(t) \ge 0$, and $f$ is the unique solution of $f' = \cF(f)$ with the prescribed initial data.

By Cauchy--Schwarz on each half-path from the killed endpoint to $v_{j_*} = 1$, the energy of $v$ is at least $2/R$, while testing with the symmetric extension $h_i = R_i/R$ of energy $2/R$ yields
\begin{equation}\label{eq:resistance-bounds}
  \frac{2}{M R} \le \kappa_k \le \frac{2}{R \sum_{i=1}^N \omega_i h_i^2}.
\end{equation}
Here $R = k^{-1} + (1 - r^{-(j_*-1)})/b$ and $M = 2(r^m - 1)/(r - 1) + \1_{N\text{ odd}} r^m$. When $0 < \alpha < 1$, we have $Nb \to \infty$, $R \sim 1/b$, $M \sim r^{N/2}/b$, and $h_i = 1 - o(1)$ uniformly at distance at least $N/4$ from both ends (whose complementary $\omega$-weight is $o(M)$), giving $\kappa_k \sim 2/(MR) \sim 2b^2 r^{-N/2}$.

When $\alpha = 1$, $\omega_i \asymp 1$, $R \asymp N$, and $h_i \ge c$ on the middle half, giving $\kappa_k \asymp N^{-2}$. In both cases $\kappa_k M R \le C$ and $\sum_i v_i \ge c N$, and $\kappa_p/\kappa_q \to 1$ because the two forms differ only in the killing factor (ratio in $[1, p/q]$).

To turn the eigenvalue estimate into a time estimate we must control the prefactor even near the endpoints. Let $u = \int_0^\infty f(t)\,dt$ solve $-B^{(k)}u = \mathbf{1}$. Summation from the left gives $k u_1 = M/2$ and $\omega_i p(u_{i+1} - u_i) = M/2 - \sum_{j \le i} \omega_j$. Thus $u_i \le M R_i/2 \le M R v_i/2$ on the left, and reflection gives the corresponding bound on the right.

By monotonicity $f_i(1/\kappa_k) \le \kappa_k u_i \le C v_i$, while $\mathbf{1} \ge v$. Applying $e^{t B^{(k)}}$ to these two comparisons, and using the trivial bound before the first comparison time, gives $c N e^{-\kappa_k t} \le \sum_i f_i(t) \le C N e^{-\kappa_k t}$ for $t \ge 0$. The problems with $k = q$ and $k = p$ bound the unequal-killing problem from the two sides. Since $\kappa_p/\kappa_q \to 1$, both give $T_{\mathrm{loc}}(\delta) \sim (\log N)/\kappa_N$.
\end{proof}

\subsection{Breakdown of deterministic height relaxation below criticality}\label{subsec:obs-splitting}

There is a different obstruction to using the deterministic part of the height equation below $\alpha = 1/2$ at the half reservoirs. The two leading eigenvectors are even and odd combinations of profiles localized at the opposite endpoints. Their eigenvalues are exponentially close.

\begin{theorem}[Exponential spectral collapse below criticality]\label{thm:obs-splitting}
For $L = R = 1/2$ and $0 < \alpha < 1/2$, let $x = 2\sqrt{pq} = \sqrt{1 - b^2}$. The gap $g_* = E_0 - E_1$ of the deterministic height matrix $H$ in~\eqref{eq:H-def} satisfies
\[
  \frac{g_*}{N^2} \sim b^4 x^N.
\]
Consequently, the physical relaxation time of the second deterministic height-exponential mode relative to the first is of order $b^{-4}(1 - b^2)^{-N/2}$.
\end{theorem}

\begin{proof}
It is convenient to return to the raw physical-time drift matrix $A = N^{-2} H - (1 - 2s)I$ from Section~\ref{sec:basics}, which has diagonal $-1$ in the interior, $-1/2$ at both ends, and off-diagonals $s = x/2$. For $0 < z < 1$ and $\epsilon \in \{+1, -1\}$, the even or odd vector $u_i = z^i + \epsilon z^{N-i}$ satisfies $(A u)_i = E(z) u_i$ at all interior indices with $E(z) = s(z + z^{-1}) - 1$. Both endpoint equations reduce by symmetry to
\begin{equation}\label{eq:splitting-root}
  x - z = \epsilon z^{N+1}(1 - x z),
\end{equation}
since $2z((E(z) + 1/2)u_0 - s u_1) = (x - z) - \epsilon z^{N+1}(1 - x z)$.

Let $h = b^2 x^{N+1}$. Because $N b^2 \to \infty$ polynomially and $x^N \le e^{-N b^2/2}$, we have $Nh \to 0$ and $h/(1 - x) \to 0$. Uniformly on $[x - 2h, x + 2h] \subset (0,1)$, we have $z^{N+1}(1 - x z) = h(1 + o(1))$, so the intermediate value theorem yields roots $z_\epsilon = x - \epsilon h(1 + o(1))$ for $\epsilon = \pm 1$.

Both corresponding eigenvalues exceed $2s - 1$ since $z + z^{-1} > 2$, and there can be at most two eigenvalues exceeding $2s - 1$ because on the codimension-two subspace $\{u_0 = u_N = 0\}$ the quadratic form of $A$ is at most $(2s - 1)\|u\|_2^2$ via $2 u_i u_{i+1} \le u_i^2 + u_{i+1}^2$. Since $E'(z) = s(1 - z^{-2}) < 0$ satisfies $-E'(z) \sim s b^2 / x^2$ uniformly between the roots, these are the top two eigenvalues, and their difference is asymptotic to $2 h\,s b^2 / x^2 = b^4 x^N$.
\end{proof}

At criticality the loss in the optimal first moment is a factor of order $\log N$. The requirement of a uniform local drift bound has a different cost, of exponential scale $\exp(c N b)$. Below criticality the two height modes give the exponential scale $\exp(c N b^2)$. This last calculation suggests looking for an observable that measures the fluctuations of the current directly.

\section{A current lower bound at the half reservoirs below criticality}\label{sec:subcrit}

We return to \emph{physical} time and take $L = R = 1/2$, except when differentiating in $L$ at $(1/2, 1/2)$. Throughout this section $0 < \alpha < 1/2$. Ferrari and Schmid~\cite[Theorem~1.1]{FS26} obtained mixing of order $N^{3/2+\alpha}$ for $0 < \alpha < 1/2$ under their bias scaling. We give an independent proof of the lower bound $t_N(\varepsilon) \ge c_\varepsilon N^{3/2}/b$.

Our observable comes from compensating the left boundary current in the two directions of time. When we add the resulting martingales, the current cancels. What remains is an increment of a function of the configuration. Its variance is controlled by the response of the stationary current to the left reservoir density.

\begin{theorem}[Independent triple-point lower bound]\label{thm:subcrit}
For $L = R = 1/2$ and $0 < \alpha < 1/2$ under~\eqref{eq:bias-scaling},
\[
  \lim_{\tau \downarrow 0} \liminf_{N \to \infty} d_N\bigl(\tau N^{3/2}/b\bigr) = 1.
\]
In particular, for every fixed $0 < \varepsilon < 1$ there exists $c_\varepsilon > 0$ such that $t_N(\varepsilon) \ge c_\varepsilon N^{3/2}/b$ for all sufficiently large $N$.
\end{theorem}

\subsection{The stationary response to a change of density}\label{subsec:stat-func}

Although the stationary law at the half reservoirs is a product, differentiating the law in just one reservoir takes us off the product line. We use the stationary generating function to compute this derivative. We will need its value both at zero tilt and under a small positive tilt.

Set $u = q/p \in (0,1)$, $A = (1 - L)/L$, and $C = R/(1 - R)$ (symbols local to this subsection). On words in two noncommuting letters $d, e$, define a linear functional $[\,\cdot\,]$ by
\begin{equation}\label{eq:word-alg}
  de - u ed = 1 - u, \qquad
  [e W] = (A - u)[W] + u A[d W], \qquad
  [W d] = (C - u)[W] + u C[W e], \qquad
  [1] = 1,
\end{equation}
where the first relation holds inside every word. Moving $d$ past $e$ reduces words of degree $n$ to ordered monomials $e^j d^{n-j}$ and shorter words. If $h_j$ denotes the value of the ordered monomial, the left relation gives $h_j = u^j A h_{j-1} + \text{shorter}$ for $j \ge 1$ by $d e^{j-1} = u^{j-1} e^{j-1} d + (1 - u^{j-1}) e^{j-2}$, and the right relation gives $h_0 = u^n C h_1 + \text{shorter}$. In the commutation formula the term of lower degree is absent for $j=1$.

The only division in the induction is by $1 - u^{n+1} AC$. Hence there is at most one solution, with rational entries regular near $AC = 1$. We construct it below on an open set. After clearing denominators the identities are polynomial and thus persist wherever the entries are regular.

To see the link with the exclusion process, put $D = (1 + d)/b$ and $E = (1 + e)/b$. Expanding~\eqref{eq:word-alg} yields
\[
  p DE - q ED = D + E, \qquad
  \bigl[(pL E - q(1-L)D)W\bigr] = [W], \qquad
  \bigl[W(p(1-R)D - qR E)\bigr] = [W].
\]
We assign each configuration $\eta$ the bracket weight of the word with $D$ at particles and $E$ at holes. The interior probability flux telescopes via $\bar{X}_i X_j - X_i \bar{X}_j$ ($X_0 = E, X_1 = D, \bar{X}_0 = 1, \bar{X}_1 = -1$), and the two boundary relations cancel the end terms.

Along $AC = 1$ the scalars $d = C, e = A$ satisfy~\eqref{eq:word-alg} with positive product weights, so by continuity all weights are positive in a neighborhood of $AC = 1$ for fixed $N$, yielding the unique invariant measure $\pi_{L,R}$. Define
\[
  Z_n(v) = \bigl[(e^v(1 + d) + e^{-v}(1 + e))^n\bigr], \qquad
  B_n(v) = \bigl.\partial_A \log Z_n(v)\bigr|_{A = C = 1},
\]
with $Z_0 = 1$ and $Z_n(v) = (4\cosh v)^n$ at $A = C = 1$. By the left boundary relation the stationary current is $j = b Z_{N-1}(0)/Z_N(0)$. Since $A = (1 - L)/L$ satisfies $\partial_L A|_{L=1/2} = -4$ and $Z_{N-1}(0)/Z_N(0) = 1/4$ at $A = C = 1$, differentiating in $L$ gives
\begin{equation}\label{eq:dLj}
  \partial_L j\big|_{L = R = 1/2} = b\bigl(B_N(0) - B_{N-1}(0)\bigr).
\end{equation}
Reversing words while swapping $(e, d)$ interchanges $(A, C)$. Evaluating $Z_n(v)$ on the product line $C = 1/A$ (where $d = 1/A, e = A$) and differentiating at $A = 1$ gives
\begin{equation}\label{eq:Bn-antisym}
  B_n(v) - B_n(-v) = -\frac{n}{2}\tanh v.
\end{equation}

\begin{lemma}[Stationary response estimates]\label{lem:Bn-bounds}
Under~\eqref{eq:bias-scaling} with $0 < \alpha < 1/2$,
\begin{equation}\label{eq:Bn-est}
  0 \le B_N(0) \le C_0\sqrt{N}, \qquad
  0 \le B_N(0) - B_{N-1}(0) \le \frac{C_0}{\sqrt{N}}.
\end{equation}
Moreover, for every fixed $K > 0$, $B_N(K/\sqrt{N}) \ge 0$ for all sufficiently large $N$.
\end{lemma}

\begin{proof}
The continuous $q$-Hermite polynomials give a representation of~\eqref{eq:word-alg} in which the sum of the two letters acts by multiplication. We derive the needed special case of the Askey--Wilson representation~\cite{USW04}. Write $(a)_j = \prod_{i=0}^{j-1}(1 - a u^i)$, $(a)_\infty = \prod_{i\ge 0}(1 - a u^i)$, $P_j = (u)_j$, and $\qbin{j}{k} = P_j/(P_k P_{j-k})$ ($0 \le k \le j$, zero otherwise), abbreviating products of lists by $(a_1,\ldots,a_r)_\infty = \prod_\ell (a_\ell)_\infty$.

The identity for the reciprocal product follows by comparing coefficients in $(1-x)/(x)_\infty=1/(ux)_\infty$. We obtain $(x)_\infty^{-1} = \sum_{j \ge 0} x^j/P_j$ ($|x| < 1$) and the finite expansion $(x)_m = \sum_{k=0}^m \qbin{m}{k}(-x)^k u^{k(k-1)/2}$ by induction via $\qbin{m+1}{k} = \qbin{m}{k} + u^{m+1-k}\qbin{m}{k-1}$. Passing to the limit gives $(x)_\infty = \sum_{k\ge 0}(-x)^k u^{k(k-1)/2}/P_k$.

For $z = e^{i\theta}$ ($0 \le \theta \le 2\pi$), put $X = z + z^{-1}$ and $H_j(X) = \sum_{k=0}^j \qbin{j}{k} z^{j-2k}$, so $\sum_{j \ge 0} H_j(X) t^j/P_j = (tz, t/z)_\infty^{-1}$ and $X H_j = H_{j+1} + (1 - u^j)H_{j-1}$ ($H_{-1} = 0$). Define the probability measure
\[
  d\nu(\theta) = \frac{P_\infty}{4\pi}(z^2, z^{-2})_\infty\,d\theta.
\]
For $T(x) = (x, u/x)_\infty$, the functional equation $T(ux) = -x^{-1} T(x)$ forces the coefficient of $x^j$ in its Laurent expansion to be $(-1)^j u^{j(j-1)/2}$ times its constant term $\sum_{k\ge 0} u^{k^2}/P_k^2 = 1/P_\infty$ (Durfee-square partition decomposition of $\prod_{i\ge 1}(1 - u^i)^{-1}$). Using $(x, 1/x)_\infty = (1 - 1/x)T(x)$ yields $\int z^{2l}\,d\nu = (-1)^l(u^{l(l-1)/2} + u^{l(l+1)/2})/2$ and $\int z^{2l+1}\,d\nu = 0$.

Consequently $\int H_{2m}\,d\nu = 0$ for $m \ge 1$ (factoring the $k=0$ terms produces $(u^{1-m})_{2m} = (u^{-m})_{2m} = 0$), odd $H_j$ integrate to zero, and the three-term recurrence yields $\int H_i H_j\,d\nu = \1_{i=j} P_i$.

For the boundary relations we need the following product formula. Induction in $i$ using the $q$-binomial identity gives
\begin{equation}\label{eq:H-prod}
  H_i H_j = \sum_{k=0}^{\min(i,j)} \qbin{i}{k}\qbin{j}{k} P_k H_{i+j-2k}.
\end{equation}

Indeed, if $l_{i,j,k}$ is the coefficient on the right, extended by zero outside the summation range, the recurrence for $H_i$ requires
\[
 l_{i+1,j,k}=l_{i,j,k}+(1-u^{i+j-2k+2})l_{i,j,k-1}-(1-u^i)l_{i-1,j,k-1}.
\]
This follows by substituting $l_{i,j,k}=P_iP_j/(P_kP_{i-k}P_{j-k})$ in range and canceling common factors. The initial case is $H_0=1$.
On the basis $\{H_j\}$, let $e$ raise the index ($e H_j = H_{j+1}$) and $d$ lower it ($d H_j = (1 - u^j)H_{j-1}$), realizing $de - ued = 1 - u$ and $d + e = X$. Set $h_j(a, f) = \sum_{k=0}^j \qbin{j}{k} a^{j-k} f^k$. For $|a|, |f| < 1$, multiplying the generating series at $a, f$ and inserting~\eqref{eq:H-prod} identifies $\sum_{j \ge 0} h_j(a,f) H_j(X)/P_j$ with $V_{a,f}(X) = (af)_\infty/(az, a/z, fz, f/z)_\infty$.

If $z = \sqrt{c/d'}$, we scale the parameters $a,f$ by $\sqrt{cd'}$ and use $h_j(c,d')=(\sqrt{cd'})^j H_j(X)$ for consistent square roots. Thus the same identity yields the pairing
\begin{equation}\label{eq:V-pair}
  \int V_{a,f} V_{c,d'}\,d\nu
  = \sum_{j \ge 0} \frac{h_j(a,f) h_j(c,d')}{P_j}
  = \frac{(afcd')_\infty}{(ac, ad', fc, fd')_\infty}
\end{equation}
for $|a|, |f|, |c|, |d'| < 1$. All series converge absolutely there by geometric decay of the scaled powers, and zero parameters follow by continuity.

Since $h_{j+1} = (a+f)h_j - af(1 - u^j)h_{j-1}$, pairing $\langle V_{a,f}|$ on the left and $|V_{c,d'}\rangle$ on the right at $(a, f, c, d') = (A, -u, C, -u)$ and normalizing by~\eqref{eq:V-pair} constructs~\eqref{eq:word-alg} on an open set. Indeed the left pairing on $H_j$ is $h_j(a,f)$, so the recurrence gives the left boundary relation. The right relation follows by adjointness of $d$ and $e$ since $P_j=(1-u^j)P_{j-1}$.

Applying the same representation to the rescaled letters $e^v d, e^{-v} e$ sets $(a, f, c, d') = (A e^{-v}, -u e^{-v}, C e^v, -u e^v)$ (preserving $afcd' = u^2 AC$), expressing $Z_n(v)$ as the integral of $(2\cosh v + X)^n$ against
\begin{equation}\label{eq:Zn-int}
  \frac{(af, cd', ac, ad', fc, fd')_\infty}{(afcd')_\infty}
  \frac{d\nu}{\prod_{h \in \{a,f,c,d'\}}(hz, h/z)_\infty}
\end{equation}
whenever all four parameters have modulus less than $1$. The denominator counts the four parameters with multiplicity.

The difficulty is that one parameter crosses the unit circle. To continue past $c = 1$, fix $v > 0$ with $u e^v < 1$ and take $A$ near $1$ so that $a < 1$ and $u^2 A < 1$. We subtract $(2\cosh v + c + c^{-1})^n$ from both $Z_n(v)$ and the test polynomial $(2\cosh v + X)^n$. The resulting polynomial contains the factor $X - c - c^{-1} = -(1 - cz)(1 - c/z)/c$. It cancels the factors $(1 - cz)(1 - c/z)$ in~\eqref{eq:Zn-int} that could become singular.

The integral is now real analytic locally at each $c \in (0, e^v]$, with local series converging uniformly in $z$ since $u c < 1$ and the other parameters stay inside the unit disk. The left side is rational in $(A,C)$ with nonvanishing denominators. The identity therefore continues to $c = e^v$, that is, $C = 1$.

On differentiation in $A$ at $A = C = 1$, only the derivative of the vanishing factor $(ac)_\infty = (A)_\infty$ contributes. Its derivative is $-P_\infty$. Since $c = e^v > 1$, we can restore the canceled factors. We obtain $B_n(v)$ as the integral of $1 - ((2\cosh v + X)/(4\cosh v))^n$ against the positive measure in~\eqref{eq:Zn-int} with $(ac)_\infty$ replaced by $P_\infty$ at $A = C = 1$. Thus $B_n(v) \ge 0$ for $v > 0$ satisfying $u e^v < 1$. This includes $v = K/\sqrt{N}$ for large systems because $-\log u \ge 2b$.

For the limit at zero tilt we fix $N, u$ and send $v \downarrow 0$. Putting $S = \sin^2(\theta/2)$ and $Y = \sinh^2(v/2)$, the initial denominator pairs for $a, c$ multiply to $16(S + Y)^2$, the numerator from $(z^2, z^{-2})_\infty$ contributes $16 S(1 - S)$, and the test function is bounded by $n(S + Y)/(1 + 2Y)$, while the remaining infinite products stay uniformly bounded. Dominated convergence yields
\begin{equation}\label{eq:Bn-int}
  B_n(0) = \frac{1}{4\pi}\int_0^{2\pi} \frac{1 - S}{S}\bigl(1 - (1 - S)^n\bigr) W(\theta)\,d\theta,
  \qquad
  W(\theta) = \prod_{j \ge 1} \frac{1 + 4 u^{2j-1}\sin^2\theta/(1 - u^{2j-1})^2}{1 + 4 u^{2j}\sin^2\theta/(1 - u^{2j})^2},
\end{equation}
where $\prod_{j\ge1}(1-u^{2j}) = P_\infty (-u)_\infty$ normalizes the prefactor at $\theta = 0$ to $1$.

It remains to bound the infinite product uniformly as the bias goes to zero. For $h = -\log u$ the function $f(x) = \log(1 + \sin^2\theta/\sinh^2(hx/2))$ is nonnegative, decreasing and convex on $x > 0$. Its successive differences $f(j) - f(j+1)$ are nonnegative and decreasing. Splitting their telescoping sum into odd and even terms, the odd sum exceeds the even sum by at most the first difference. Hence $\sum_{j \ge 1}(f(2j-1) - f(2j)) \le \frac{1}{2}f(1) + \frac{1}{2}(f(1) - f(2))$. Since $\sinh h/\sinh(h/2) = 2\cosh(h/2)$ is bounded, we obtain $1 \le W(\theta) \le C e^{f(1)/2} \le C(1 + |\sin\theta|/b)$.

We put $x = \min(\theta, 2\pi - \theta)$, so $S \asymp x^2$. With $1 - (1 - S)^N \le \min(NS, 1)$, splitting the integral at $x = 1/\sqrt{N}$ gives $B_N(0) \le C(\sqrt{N} + (1 + \log N)/b) \le C_0\sqrt{N}$, since $b\sqrt{N}$ grows polynomially. Subtraction in~\eqref{eq:Bn-int} for $N$ and $N-1$ leaves the integrand $(1 - S)^N W(\theta) \le C e^{-c N x^2}(1 + x/b)$. Its integral is $O(N^{-1/2} + (Nb)^{-1}) = O(N^{-1/2})$, proving~\eqref{eq:Bn-est}.
\end{proof}

\subsection{An observable from the two directions of time}\label{subsec:forward-back}

To turn the response estimate into a bound on fluctuations we use particle-hole symmetry. Let $\cL$ denote the generator at $L = R = 1/2$ and $\cL^*$ its transpose, which is the time-reversed generator in the uniform product stationary law $\pi$. Particle-hole complementation $(\cC\eta)_i = 1 - \eta_i$ also transposes all transition rates (including both reservoirs), so $\cC\cL = \cL^*\cC$. Set $\zeta(\eta) = \eta_1 - 1/2$ and define (locally to this section)
\[
  H_0(\eta) = \bigl.\partial_L \log \pi_{L,R}(\eta)\bigr|_{L = R = 1/2}, \qquad
  F = \frac{1}{4}(H_0 \circ \cC), \qquad
  F^* = -\frac{1}{4} H_0, \qquad
  T = F - F^*.
\]
Differentiating $\pi_{L,R}\cL_{L,R} = 0$ at $(1/2, 1/2)$ gives $\cL^* H_0 = -2\zeta$ (the incoming minus outgoing rate derivative at site~$1$, divided by uniform mass, equals $p + q = 1$ when $\eta_1 = 1$ and $-1$ when $\eta_1 = 0$), and hence
\[
  \cL F = \frac{1}{2}\zeta, \qquad \cL^* F^* = \frac{1}{2}\zeta.
\]

\begin{lemma}[Bounded differences and current-variance control]\label{lem:T-var}
Changing a single coordinate of $\eta$ changes $F$ or $F^*$ by at most $1$. Under the stationary process at $L = R = 1/2$,
\begin{equation}\label{eq:T-var}
  \E_\pi\bigl[(T(\eta(t)) - T(\eta(0)))^2\bigr] \le 2 t\,\partial_L j\big|_{L = R = 1/2}.
\end{equation}
\end{lemma}

\begin{proof}
By exponential convergence for fixed $N$, the unique mean-zero solution of $\cL F = \zeta/2$ is $F = -\frac{1}{2}\int_0^\infty \cP_s \zeta\,ds$. For two states differing by a single extra particle, the basic coupling preserves that discrepancy until removal. The difference in $\frac{1}{2}\cP_s\zeta$ is the rate at which that discrepancy exits through the left end (total left boundary rate $1/2$), whose integral over $s \ge 0$ is a probability in $[0,1]$. Complementation transfers this $1$-Lipschitz bound to $F^*$.

Let $J_t$ count net injections minus removals at site~$1$ up to time $t$. Its conditional rate is $b/4 - \zeta/2$, so $M_t = J_t - tb/4 + F(\eta(t)) - F(\eta(0))$ is a mean-zero compensated jump martingale. For the variance, the current alone contributes $1/4$ per unit time. The signed incoming and outgoing rates at a state are $b/4 + \zeta/2$ and $b/4 - \zeta/2$, respectively. Their difference gives $\pi(\zeta F)$ for the mean rate of the product of the current increment and the increment of $F$. This product occurs twice in the square, whereas the squared increments of $F$ contribute $-2\pi(F\cL F) = -\pi(\zeta F)$. Consequently
\[
 \frac{\operatorname{Var}_\pi(M_t)}{t}
 = \frac14+2\pi(\zeta F)-\pi(\zeta F)
 = \frac14-\frac14\pi(\zeta H_0)
 = \frac12\partial_L j.
\]
The middle equality uses complementation. For the last one, differentiating the stationary mean of $pL(1-\eta_1) - q(1-L)\eta_1$ gives $1/2 - \frac{1}{2}\pi(\zeta H_0)$.

On the reversed path, $-J_t + tb/4 + F^*(\eta(0)) - F^*(\eta(t))$ has the identical variance by complementation ($F^* = -F \circ \cC$). Adding the two martingales cancels $J_t - tb/4$ and leaves $T(\eta(t)) - T(\eta(0))$, so $(x + y)^2 \le 2(x^2 + y^2)$ yields~\eqref{eq:T-var}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:subcrit}]
We seek an initial distribution under which the observable is far from its stationary mean and whose density has bounded second moment. For this purpose consider the tilted product law $d\nu_v/d\pi = D_v = \exp(v\sum_{i=1}^N(2\eta_i - 1))/(\cosh v)^N$. Differentiating $Z_N(v)/Z_N(0)$ in $L$ at $(1/2, 1/2)$ gives $\nu_v(H_0) = -4(B_N(v) - B_N(0))$, and~\eqref{eq:Bn-antisym} with complementation gives
\[
  \nu_v(T) = -2\bigl(B_N(v) - B_N(0)\bigr) - \frac{N}{2}\tanh v.
\]
For $v = K/\sqrt{N}$ with a large fixed $K > 0$, Lemma~\ref{lem:Bn-bounds} and $\tanh v / v \to 1$ give $\nu_v(T) \le (2 C_0 - K/4)\sqrt{N}$ eventually. Because $T$ changes by at most $2$ under any single-site flip (Lemma~\ref{lem:T-var}), revealing coordinates sequentially gives $\operatorname{Var}_\pi(T) \le 4N$ and $\operatorname{Var}_{\nu_v}(T) \le 4N$ via orthogonal martingale differences. Moreover, $\pi(D_v^2) = (1 + \tanh^2 v)^N \le e^{K^2}$.

We first fix $B > 0$ and then take $K$ so large that $2 C_0 - K/4 \le -3B$. By Chebyshev's inequality, $\nu_v(T > -2B\sqrt{N}) \le 4/B^2$ and $\pi(T \le -B\sqrt{N}) \le 4/B^2$ (since $\pi(T) = 0$). At $t = \tau N^{3/2}/b$, combining~\eqref{eq:dLj},~\eqref{eq:Bn-est},~\eqref{eq:T-var}, and Cauchy--Schwarz against $D_v$ gives
\[
  \Prob_{\nu_v}\bigl(|T(\eta(t)) - T(\eta(0))| \ge B\sqrt{N}\bigr)
  \le \frac{\E_{\nu_v}|T(\eta(t)) - T(\eta(0))|}{B\sqrt{N}}
  \le e^{K^2/2}\left(\frac{2 C_0 \tau}{B^2}\right)^{1/2}.
\]
Testing the event $\{T \le -B\sqrt{N}\}$ yields the lower bound
\[
  d_N(t) \ge 1 - \frac{8}{B^2} - e^{K^2/2}\left(\frac{2 C_0 \tau}{B^2}\right)^{1/2}
\]
by convexity of the total-variation norm over initial states. Sending $\tau \downarrow 0$ and then $B \to \infty$ completes the proof.
\end{proof}

\section{A transport lower bound for arbitrary reservoirs}\label{sec:transport}

Starting with an empty segment, one can bound the mass to the right of a moving point by the integrated flux past it. A stationary lower bound for the same mass then gives a test for total variation. The estimate needs only a one-sided bound on the space-time average of neighboring occupations.

\begin{theorem}[Ballistic transport lower bound]\label{thm:transport}
Assume~\eqref{eq:bias-scaling} with $0 < \alpha < 1$, and fix $L, R \in (0,1)$. Define
\[
  m = \max\bigl\{\min(L, R),\, 1 - \max(L, R)\bigr\}, \qquad
  T(m) = \begin{cases} 1/(1 - m), & m \le 1/2, \\ 4m, & m \ge 1/2. \end{cases}
\]
Then for every fixed $0 < T < T(m)$, we have $d_N(T N / b) \to 1$ as $N \to \infty$.
\end{theorem}

\begin{proof}
Reflection followed by particle-hole interchange preserves the rightward rate $p$, maps $(L, R)$ to $(1 - R, 1 - L)$, and leaves $d_N$ invariant. We may therefore assume $m = \min(L, R)$ and start from the empty configuration. We rescale time to $t = u b / N$. For any $C^1$ test function $w(t, x) \ge 0$ supported in a compact subinterval of $(0,1)$ uniformly over $t \in [0, T]$ with $W = \int_0^T\int_0^1 w(t,x)\,dx\,dt > 0$, define
\[
  \cI(f) = \int_0^T \frac{1}{N}\sum_{i=1}^N w(t, i/N) f_i(\eta(t))\,dt, \qquad
  r = \cI(\eta_i), \qquad c_k = \cI(\eta_i \eta_{i+k}).
\]
The needed lower bound on the pair average is the assertion that for every $\delta > 0$,
\begin{equation}\label{eq:cauchy-corr}
  \Prob\bigl(c_1 < r^2 / W - \delta\bigr) \longrightarrow 0.
\end{equation}

We apply the drift formula to $N^{-1}\sum_i w(t, i/N)\eta_i\eta_{i+k}$ and divide by the time acceleration $N/b$. The endpoint values and the integrated $\partial_t w$ term disappear since $b/N \to 0$. The jump size before division is $O(1/N)$ and the total scaled rate is $O(N^2/b)$, so after division the martingale variance is $O_T(b/N^2) \to 0$. Thus the time integral of the unscaled generator tends to zero in probability.

Replacing $p, q$ by $1/2$ in this generator costs $O_T(b) \to 0$, since only four bonds can affect a product and $w$ is supported away from the boundary. With symmetric rate $1/2$, products at separation $k \ge 2$ give $c_{k+1} - 2 c_k + c_{k-1} + O_T(1/N)$. At $k = 1$ the middle swap leaves $\eta_i \eta_{i+1}$ unchanged, giving $c_2 - c_1 + O_T(1/N)$. Induction yields $c_k - c_1 \to 0$ in probability for each fixed $k \ge 1$.

We now average over separations. For $a_i = K^{-1}\sum_{j=0}^{K-1}\eta_{i+j}$ with $K$ fixed and large, translation of the test function gives $\cI(a) = r + O_T(K/N)$ and $\cI(a^2) = r/K + (1 - 1/K)c_1 + o_p(1)$. Cauchy--Schwarz gives $\cI(a^2) \ge \cI(a)^2/\cI(1)$ with $\cI(1) \to W$. Letting $K \to \infty$ after $N \to \infty$ proves~\eqref{eq:cauchy-corr}. Maximizing $(1 - v)r - r^2/W$ over $r \ge 0$ now shows that for any fixed $v \ge 0$ and $\delta > 0$,
\[
  \cI\bigl(\eta_i(1 - \eta_{i+1}) - v\eta_i\bigr) \le \frac{W}{4}(1 - v)_+^2 + \delta
\]
with probability tending to $1$.

To bound the mass to the right of $0 \le x < 1$ at the terminal time, let $v = x/T$ and choose $0 < 4h < 1 - x$. With $g$ the cumulative distribution function of the $C^2$ density proportional to $z^3(1 - z)^3\1_{(0,1)}(z)$, put $f(t, y) = g((y - vt - h)/h) - g((y - 1 + 2h)/h)$. This function rises from $0$ to $1$ on $[vt + h, vt + 2h]$ and falls from $1$ to $0$ on $[1 - 2h, 1 - h]$. The derivative $w \ge 0$ of the rising part satisfies $W = T$ and $\partial_t f = -v w$.

The martingale for $N^{-1}\sum_i f(t, i/N)\eta_i$ has variance $O_T(1/(b N^2)) \to 0$, and the boundary terms vanish by support. The conditional flux across $\{i, i+1\}$ is $q(\eta_i - \eta_{i+1}) + b\eta_i(1 - \eta_{i+1})$. In the scaled drift it is multiplied by $(f(t,(i+1)/N) - f(t,i/N))/b$. Summation by parts bounds the symmetric contribution by $O_h(1/(bN)) \to 0$. In the asymmetric part, replacing the finite difference by $N^{-1}\partial_y f$ costs $O_h(1/N)$. Dropping the nonpositive contribution from the falling edge gives an upper bound, so from the empty start~\eqref{eq:cauchy-corr} yields
\[
  \Prob_{\mathrm{empty}}\left(\frac{1}{N}\sum_{i=1}^N f(T, i/N)\eta_i > \frac{T}{4}(1 - x/T)_+^2 + \delta\right) \longrightarrow 0.
\]
Under $\pi_N$, Lemma~\ref{lem:chain} and the Bernoulli variance bound $1/N$ give a lower bound of $m(1 - x - 4h) - \delta$ for the same sum with probability $1 - o(1)$. For $m \ge 1/2$ we set $x = 0$, which gives $T/4 < m$. For $m < 1/2$ we take $x = T(1 - 2m) \in (0, 1)$. Then $T(1 - x/T)^2/4 = T m^2 < m(1 - x)$ since $T(1 - m) < 1$. Choosing $h$ and then $\delta$ small enough separates the two laws with probability tending to $1$.
\end{proof}

\section{Rational bounds for finite chains}\label{sec:finite}

The lower bounds above use particular initial configurations. For a finite chain one can enclose $d_N(u)$ and $t_N(\varepsilon)$ by considering every starting state. We truncate the uniformization series at a nonnegative index $K$ and normalize the partial sum, so that all operations are rational.

\begin{proposition}[Certified worst-start total-variation enclosures]\label{prop:finite-cert}
For any rational rates in the Liggett convention with $0 < q \le p < 1$ and $L, R \in (0,1)$, and any rational physical time $u \ge 0$, let $Q$ be the row generator of the $2^N$-state chain and solve $\pi Q = 0$, $\pi\mathbf{1} = 1$ by rational elimination. Choose a rational uniformization rate $\Lambda \ge \max_i (-Q_{ii})$, put $B = I + Q/\Lambda$, $x = \Lambda u$, and pick an integer $K$ with $x < K + 2$. Define
\[
  S = \sum_{j=0}^K \frac{x^j}{j!}, \qquad
  T = \sum_{j=0}^K \frac{x^j}{j!} B^j, \qquad
  E = \frac{x^{K+1}}{(K+1)!}\,\frac{1}{1 - x/(K+2)}.
\]
Writing $d' = \max_\eta \|(T/S)(\eta,\cdot) - \pi\|_{\TV}$, we have
\[
  \max(0,\, d' - E/S) \le d_N(u) \le \min(1,\, d' + E/S).
\]
\end{proposition}

\begin{proof}
Replacing one redundant equation of $\pi Q = 0$ by $\pi\mathbf{1} = 1$ produces a nonsingular rational system by Lemma~\ref{lem:chain}. Expanding $\exp(uQ) = e^{-x}\exp(xB)$ expresses the transition matrix as a Poisson mixture of stochastic matrices $B^j$. For $K > x - 2$, the omitted tail of $e^x$ is at most the geometric majorant $E$, with equality at $u=0$. Truncating at $K$ and renormalizing by $S$ changes each row in total variation by at most the tail bound $E/(S + E) \le E/S$, and taking the maximum over all $2^N$ initial rows preserves the enclosure without assuming that extreme configurations maximize total variation. Since $E/S \to 0$ as $K \to \infty$, the enclosure width can be made arbitrarily small.
\end{proof}

In \texttt{verify.py}, let $c$ be a common denominator of the entries of $Q$, set $\ell = c\Lambda \in \Z_{>0}$ and $M = c Q + \ell I$, and write $u/c = U/V$ with integers $U \ge 0, V > 0$. Both $(U M)^k$ and $k! V^k T_k$ are updated in integer arithmetic. The latter matrix has row sums $k! V^k S_k$, and integer division rounds the final bounds outwards.

For a mixing-time bracket at $\varepsilon \in (0,1)$, we test $u = 0$, double the upper endpoint until the upper TV bound is at most $\varepsilon$, and trisect. We refine the tail bound until one interior point can be classified relative to $\varepsilon$. This terminates since $d_N$ is strictly decreasing wherever positive. Indeed the common mass of the transition rows at every positive time gives strict contraction on signed measures of mass zero by Lemma~\ref{lem:chain}.

For $N=4$ with $p=3/5$, $L=2/3$ and $R=1/4$, the script certifies to fifteen decimal places that $d_4(7/2) \in [0.442522402572801,\, 0.442522402572802]$ at degree $K = 42$. Its default tests have the following scope.
\begin{enumerate}
\item Enumeration checks the drift $A = N^{-2}H - (1 - 2s)I$, the boundary currents~\eqref{eq:eff-currents} and the generator identity behind~\eqref{eq:wedge-id}. It checks preservation of the height order and the existence of a peak in each positive component.
\item The tests of the area drift check its cancellation under the original dynamics, the extra inward drift and the identity $r((1+d/r)^2-1)-2d=d^2/r$ used in~\eqref{eq:lik-l2}. They use $N=3$, an added rate of $1/7$ and three rational ground states $\phi$, one monotone, one convex and one concave.
\item At $N=96$, integer Sturm recurrences enclose the two largest discrete eigenvalues. For four finite Robin pairs the script brackets zeros of $(E + 2 d_0 d_1)S_E - (d_0 + d_1)C_E$ by rational Taylor bounds, where $C_E=\cosh\sqrt{2E}$ and $S_E=\sinh(\sqrt{2E})/\sqrt{2E}$ are interpreted by their power series. The gap intervals differ by less than $15/N$, and the transfer residual $B_N(E)$ changes sign across both discrete brackets. Two more tests compare $(-40,0)$ and $(-40,-40)$ for $(D_0,D_1)$ with the one- and two-Dirichlet limits.
\item The tests also cover exponents in Sections~\ref{sec:noise}--\ref{sec:upper}, the product laws, stochastic domination and the resistance bounds~\eqref{eq:resistance-bounds}. For $2\le N\le4$, $p=3/5$ and equal killing $k\in\{q,p\}$, the minimum bisection bracket over all policies matches the bracket for inward drift. At $N = 32$ and $p=4/5$ with half reservoirs, the splitting ratio in Theorem~\ref{thm:obs-splitting} satisfies $g_*/(N^2 b^4 x^N) \in [1.0001036261,\, 1.0001036262]$.
\item The script checks stationary derivatives from~\eqref{eq:word-alg}, $q$-Hermite orthogonality through index $8$, the product formula~\eqref{eq:H-prod} at $z=9/7$ and the martingale variance rate used in~\eqref{eq:T-var}. Polynomial bounds and Wallis moments enclose the integral in~\eqref{eq:Bn-int} for $B_N(0) - B_{N-1}(0) = \partial_L j/b$ to width below $10^{-9}$ and, by summation, give bounds for $B_N(0)$ at $u = 1/4$ ($N = 1, \ldots, 5$).
\item The transport tests check the two-point generator at $N=8$ and the flux optimization on a rational grid. Two uniformization rates give consistent bounds. The script gives $t_4(1/4) \in [6.02382493,\, 6.02382535]$ for $p = 3/5, L = 2/3, R = 1/4$.
\end{enumerate}
These are finite-$N$ checks at the stated parameters. The uniform estimates and limits are proved analytically in Sections~\ref{sec:basics}--\ref{sec:transport}.

\newpage
\section*{Author Contributions and Use of AI}
\addcontentsline{toc}{section}{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}